\documentclass[a4paper,11pt]{article}
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\input glyphtounicode.tex
\pdfglyphtounicode{angbracketleft}{27E8}
\pdfglyphtounicode{angbracketright}{27E9}
\pdfglyphtounicode{mu}{03BC}
\pdfglyphtounicode{nu}{03BD}
\pdfglyphtounicode{kappa}{03BA}
\pdfglyphtounicode{Omega}{03A9}
\pdfglyphtounicode{Delta}{0394}
\pdfglyphtounicode{square}{25A1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{intersectiontext}{22C2}
\pdfglyphtounicode{tfm:fplmbb/C}{2102}
\pdfglyphtounicode{tfm:fplmbb/E}{D835DD3C}
\pdfglyphtounicode{tfm:fplmbb/H}{210D}
\pdfglyphtounicode{tfm:fplmbb/P}{2119}
\pdfglyphtounicode{tfm:fplmbb/R}{211D}
\pdfglyphtounicode{tfm:fplmbb/T}{D835DD4B}
\pdfglyphtounicode{tfm:fplmbb/Z}{2124}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{radicalbigg}{221A}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{radicalBigg}{221A}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo}
\usepackage[scaled=.92]{helvet}
\usepackage{graphicx,xcolor,geometry,fancyhdr}
\usepackage[protrusion=true,expansion=true]{microtype}
\usepackage{titlesec,caption}
\usepackage[nospace,nosort,nocompress]{cite}
\definecolor{navy}{HTML}{112F44}
\definecolor{pine}{HTML}{006B6A}
\definecolor{slate}{HTML}{405B69}
\definecolor{rulegray}{HTML}{A3B9C2}
\usepackage[pdftex,bookmarksopen=true,bookmarksnumbered=true,colorlinks=true,
    linkcolor=pine,citecolor=pine,urlcolor=pine,breaklinks=true,
    pdftitle={Sharp asymptotics for critical first-passage percolation in a half-plane},
    pdfsubject={Constant terms in the mean and variance, an optimal normal approximation and a lattice Edgeworth expansion},
    pdfdisplaydoctitle=true,pdfkeywords={critical percolation, first-passage percolation, Berry-Esseen bounds, lattice Edgeworth expansion, SLE6},
    pdfauthor={Rui-Jian Li, Kai Wu and Chang-Long Yao}]{hyperref}
\graphicspath{{fig/}}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height\headrulewidth\hfill}}

\renewcommand{\subsectionmark}[1]{}
\titleformat{\section}{\normalfont\sffamily\bfseries\color{navy}\fontsize{15}{18}\selectfont}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalfont\bfseries\color{navy}\fontsize{12.3}{15}\selectfont}{\thesubsection}{.62em}{}
\titlespacing*{\section}{0pt}{13pt}{7.5pt}
\titlespacing*{\subsection}{0pt}{10pt}{4.3pt}
\newcommand{\fig}[3]{\par\addvspace{7pt}\noindent\begin{minipage}{\linewidth}
 \centering\includegraphics[width=\linewidth]{#1.pdf}
 \captionof{figure}{#3}\label{fig:#2}
 \end{minipage}\par\addvspace{7pt}}
\newtheoremstyle{paper}{7pt}{6pt}{\itshape}{}{\bfseries\color{navy}}{.}{.5em}{}
\newtheoremstyle{explain}{7pt}{6pt}{}{}{\bfseries\color{navy}}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{explain}
\newtheorem{remark}{Remark}
\newcommand{\lead}[1]{\par\smallskip\noindent{\color{navy}\bfseries #1.}\enspace}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\HH}{\mathbb H}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\law}{\mathcal L}
\newcommand{\DK}{d_{\mathrm K}}
\newcommand{\DTV}{d_{\mathrm{TV}}}

\newcommand{\norm}[2]{\lVert #1\rVert_{#2}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cC}{\mathcal C}

\newcommand{\arcG}{\mathcal S}

\newcommand{\Qref}{\hyperref[eq:Q]{\textup{(Q)}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\begin{document}
\thispagestyle{plain}
\setlength{\abovedisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{4pt}
\setlength{\belowdisplayshortskip}{5pt}
\phantomsection\pdfbookmark[1]{Title and abstract}{Title}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\begin{center}
{\color{navy}\bfseries\fontsize{18.5}{22.4}\selectfont
Sharp asymptotics for critical first-passage\\
percolation in a half-plane\par}
\vspace{5pt}
{\large Rui-Jian Li, Kai Wu and Chang-Long Yao\footnote{%
State Key Laboratory of Mathematical Sciences, Academy of Mathematics and Systems Science,
Chinese Academy of Sciences, Beijing 100190, China.
Email: \href{mailto:deducemath@126.com}{\texttt{deducemath@126.com}}.}\par}
\end{center}
\endgroup
\setcounter{footnote}{0}
\begin{list}{}{\leftmargin=10pt\rightmargin=10pt\topsep=2pt\itemsep=0pt}
\item[]\small
\hyphenpenalty=10000\relax
\textbf{\color{pine}Abstract.}
In critical Bernoulli site first-passage percolation on the triangular lattice,
let $T_n$ be the passage time from the origin to the semicircle of radius $n$
in the upper half-plane. We prove that there are finite real constants
$C_E,C_V$ and an exponent $\rho>0$ such that
\[
 \E T_n=\kappa\log n+C_E+O(n^{-\rho}),\qquad
 \Var(T_n)=\nu\log n+C_V+O(n^{-\rho}),
\]
where $\kappa=\sqrt3/(2\pi)$ and $\nu=2\sqrt3/\pi-9/\pi^2$.
The proof uses a modification of the argument of Du, Gao, Li and Zhuang
\cite{DGLZ} for sharp asymptotics of arm probabilities, relying on the
power-law convergence rate of the percolation exploration path to chordal
$\mathrm{SLE}_6$ obtained by Binder and Richards \cite{BR}.
We also prove that there exists a constant $K_0>0$, such that the Kolmogorov distance between
the law of $(T_n-\E T_n)/\sqrt{\Var(T_n)}$ and the standard normal law is
\mbox{$K_0/\sqrt{\log n}+O(1/\log n)$}. We establish the optimal order in
two ways. The first proof combines annular resampling with the
Berry--Esseen bound of Shao and Zhang \cite{SZind}. The second uses
cumulant estimates and Fourier smoothing. We then use a lattice Edgeworth
expansion to compute $K_0$ explicitly, separating the contributions of the
lattice jumps and the third cumulant.
\end{list}

\section{Introduction and main results}\label{sec:intro}
\noindent
First-passage percolation (FPP) is a stochastic growth model which was first
introduced by Hammersley and Welsh \cite{HW} in 1965. For general background
on FPP, we refer the reader to the surveys \cite{ADH,Kes}.
In classical bond FPP, the edges of a graph have i.i.d.\ nonnegative
passage times. The passage time of a path is the sum of the times of its edges.

\lead{Site FPP on the triangular lattice}
In this paper, we focus on site FPP on the
triangular lattice $\T\subset\mathbb C$ with vertex set
\[
 V(\T)=\{m+k e^{i\pi/3}:m,k\in\Z\}.
\]
Two sites $u,v$ are neighbors, written $u\sim v$, if $|u-v|=1$.
Let $(\tau(v))_{v\in V(\T)}$ be independent nonnegative random variables
with common distribution function $F$. A path $\gamma=(x_0,\ldots,x_m)$
is a finite sequence of distinct sites with $x_{j-1}\sim x_j$ for
$1\le j\le m$. Its passage time is
\[
 T(\gamma)=\sum_{j=0}^{m}\tau(x_j).
\]
Both endpoint times are included. For nonempty sets $A,B\subseteq V(\T)$
and sites $x,y$, define the set-to-set and point-to-point passage times by
\[
 T(A,B)=\inf_{\gamma:\,x_0\in A,\,x_m\in B}T(\gamma),\qquad
 T(x,y)=T(\{x\},\{y\}).
\]
We write $T_U(A,B)$ when the entire path must stay in $U$. For a point of
$\mathbb C$ off the lattice, we use a nearest site, breaking ties according
to a fixed ordering of the sites.

\newpage
\lead{The time constant and the phase transition}
If $\E\tau(0)<\infty$, Kingman's subadditive ergodic theorem \cite{Kingman}
gives a deterministic time constant $\mu(F)$ in the horizontal direction
for site FPP on $\T$,
\[
 \lim_{n\to\infty}\frac{T(0,n)}{n}=\mu(F)
 \qquad\text{almost surely and in }L^1 .
\]
Call a site open when $\tau(v)=0$ and put $p=F(0)$. The open sites form
independent site percolation with law $\Pp_p$. Its critical probability is
\[
 p_c=\inf\{p\in[0,1]:\Pp_p(0\longleftrightarrow\infty)>0\},
\]
where $0\longleftrightarrow\infty$ means that the origin belongs to an
infinite open cluster. For site percolation on $\T$, Kesten \cite{KesPerc}
proved that $p_c=1/2$.

The same $p_c$ marks the transition from linear to sublinear passage times.
Kesten \cite[Theorem~6.1]{Kes} proved the criterion for bond FPP on
$\Z^d$, $d\ge2$. His argument also applies to site FPP on $\T$.
Under the finite-mean assumption above,
\[
  \mu(F)>0\quad\text{if }F(0)<p_c,\qquad
  \mu(F)=0\quad\text{if }F(0)\ge p_c .
\]
We call FPP \emph{critical} when $F(0)=p_c$.

\lead{Bernoulli FPP and site percolation}
In Bernoulli FPP the site times have law
\[
 \Pp_p(\tau(v)=0)=p,\qquad \Pp_p(\tau(v)=1)=1-p.
\]
This is the same random configuration as Bernoulli site percolation under
the change of variables $\omega(v)=1-\tau(v)$. In percolation the usual
indicator of an open site is $\omega(v)=1$. In FPP this site costs zero.

Each site is the center of a face of the dual hexagonal lattice.
We color the face blue for time zero and red for time one. We study \emph{critical Bernoulli
FPP}, with $p=p_c=1/2$. Our main object is the passage time $T_n$ from $0$
to the semicircle $\arcG_n=\{z:|z|=n,\ \Im z\ge0\}$ along paths in the
closed upper half-plane. We specify the discrete target in Section~\ref{sec:constants}.

\fig{opening}{opening}{A minimizing path in the critical Bernoulli model. The two gold dots mark the only red sites on the path. In this configuration $T_{16}=2$.}

\newpage
\subsection{Constant terms in the mean and variance}\label{sec:constants}
We follow the boundary convention of Jiang and Yao \cite{JY}. Let $D_n$ be
the smallest connected union of hexagons covering the closed upper half-disk
of integer radius $n$. Let $\Delta_oD_n$ consist of the exterior hexagons
adjacent to an inside hexagon whose center is on or above the real line
and which meets $\arcG_n$. The terminal sites are
$\Gamma_n=\{v\in D_n:v\sim w\text{ for some }w\in\Delta_oD_n\}$. Set
\begin{equation}\label{eq:maincost}
 T_n=T_{D_n}(\{0\},\Gamma_n).
\end{equation}
Only the sites of the path inside $D_n$ are charged. Section~\ref{sec:geo}
describes the two endpoints of the target arc.

Write
\begin{equation}\label{eq:constants}
  \kappa=\frac{\sqrt3}{2\pi},\qquad \nu=\frac{2\sqrt3}{\pi}-\frac9{\pi^2}>0 .
\end{equation}
Jiang and Yao \cite[Theorem~1]{JY} proved that as $n\to\infty$,
\begin{equation}\label{eq:JY}
 \frac{T_n}{\log n}\longrightarrow\kappa\quad\text{almost surely},\qquad
 \frac{\E T_n}{\log n}\longrightarrow\kappa,\qquad
 \frac{\Var(T_n)}{\log n}\longrightarrow\nu .
\end{equation}
They related passage across a half-annulus to a count of nested interface
half-loops. In the scaling limit, chordal $\mathrm{SLE}_6$ gives the law of
the increments of the logarithmic conformal radius. This law identifies the
growth coefficient $\kappa$. A martingale decomposition then yields the
variance coefficient $\nu$.

The limits in \eqref{eq:JY} allow unbounded lower-order terms. Our first
result identifies a constant correction to each logarithmic term.

\begin{theorem}[Constant corrections]\label{th:sharp}
There exist $C_E,C_V\in\R$ and $\rho>0$ such that
\begin{align}
 \E T_n&=\kappa\log n+C_E+O(n^{-\rho}),\label{eq:mean}\\
 \Var(T_n)&=\nu\log n+C_V+O(n^{-\rho}).\label{eq:var}
\end{align}
The absolutely convergent series \eqref{eq:series} gives $C_E$ and $C_V$.
\end{theorem}
These constants can depend on the endpoint convention. We obtain them by
comparing changes in the two moments under a fixed dilation of the radius.

\begin{remark}[Moment asymptotics in the full plane]\label{rem:full}
Let $T_n^{\mathrm{full}}$ be the passage time from $0$ to the circle of
radius $n$ in the full plane, as in Yao \cite{Ylimit}. To refine Yao's
limits by the method of Theorem~\ref{th:sharp}, one would need a power-rate
coupling to radial $\mathrm{SLE}_6$ up to the stopping time that records
the annular crossings, together with stability of the count. However, the cutoff
in Binder and Richards \cite[Theorem~7.2]{BR} can occur before that time.
\end{remark}

\begin{remark}[Comparison with subcritical FPP]\label{rem:kpz}
Consider i.i.d.\ nonnegative edge times on $\Z^2$ with $F(0)<1/2$,
$\inf\operatorname{supp} F=0$ and a finite exponential moment.
The preprint \cite[Theorem~A, (1.1)]{KPZ} reports the planar KPZ bounds
\[
 \E T(0,ne_1)-n\mu(e_1)\asymp n^{1/3},\qquad
 \Var T(0,ne_1)\asymp n^{2/3},
\]
where $\mu(e_1)=\lim_{n\to\infty}n^{-1}\E T(0,ne_1)$. Both quantities
diverge in this point-to-point setting. In our critical boundary problem,
subtracting the logarithmic terms from the mean and variance leaves
$C_E$ and $C_V$, respectively, up to errors of order $n^{-\rho}$.
\end{remark}

\newpage
\subsection{The optimal rate in the central limit theorem}
Kesten and Zhang \cite{KZ} proved a central limit theorem for planar critical
bond passage times under moment and positive-gap assumptions. Their proof
uses zero-time circuits to separate successive scales. In the half-plane,
half-circuits ending on the real line play the same role. As Jiang and Yao
\cite[Remark~2]{JY} observed, the argument of \cite[(1.13)]{KZ} gives
\begin{equation}\label{eq:clt}
 W_n=\frac{T_n-\E T_n}{\sigma_n}\ \xrightarrow{\ \mathrm{law}\ }\ Z,\qquad
 \sigma_n=\sqrt{\Var(T_n)},\qquad Z\sim\mathcal N(0,1).
\end{equation}
Jiang and Yao conjectured that one may center at $\kappa\log n$.
A bias of order $(\log n)^{3/4}$ would be consistent with \eqref{eq:JY}
and larger than $\sigma_n$. Theorem~\ref{th:sharp} gives a bounded bias,
resolving this issue.

Write $\Phi$ and $\phi$ for the distribution function and density of $Z$.
We measure the error by the Kolmogorov distance
\[
 \DK(Y,Z)=\sup_{x\in\R}|\Pp(Y\le x)-\Phi(x)|.
\]
Alongside $W_n$, consider the explicit normalization
\begin{equation}\label{eq:explicit}
 Y_n=\frac{T_n-\kappa\log n}{\sqrt{\nu\log n}} .
\end{equation}
\begin{theorem}[Optimal normal approximation]\label{th:be}
For $X_n=W_n$ or $Y_n$ and all sufficiently large $n$,
\begin{equation}\label{eq:be}
 \frac{c}{\sqrt{\log n}}\ \le\ \DK(X_n,Z)\ \le\ \frac{C}{\sqrt{\log n}}
\end{equation}
with constants $0<c<C<\infty$.
\end{theorem}
Sections~\ref{sec:stein} and~\ref{sec:analytic} give two proofs of Theorem~\ref{th:be}.

\begin{remark}[Normal approximation in the full plane]\label{rem:fullclt}
For the circle time of Remark~\ref{rem:full}, set
$W_n^\circ=(T_n^{\mathrm{full}}-\E T_n^{\mathrm{full}})/\sqrt{\Var(T_n^{\mathrm{full}})}$.
The optimal rate in Theorem~\ref{th:be} and the lattice expansion in
Theorem~\ref{th:edge} hold for $W_n^\circ$ with the full-plane cumulants.
Section~\ref{sec:bulk} identifies the limiting coefficient without a rate of
convergence to radial $\mathrm{SLE}_6$. The $O((\log n)^{-1})$ remainder
there uses the cumulants at radius $n$.
\end{remark}

\begin{remark}[Law of the iterated logarithm]\label{rem:lil}
One can prove that, almost surely,
\[
 \limsup_{n\to\infty}\frac{T_n-\kappa\log n}{L_n}=1,\qquad
 \liminf_{n\to\infty}\frac{T_n-\kappa\log n}{L_n}=-1,
\]
where $L_n=\sqrt{2\nu\log n\,\log\log\log n}$. The same limits hold
with center $\E T_n$. We omit the proof.
\end{remark}

\subsection{A first-order expansion and the leading constant}\label{sec:refined}
Two effects contribute at order $(\log n)^{-1/2}$. The integer values of
$T_n$ give rise to jumps in its distribution function, while the third
cumulant produces a smooth correction. For $y\in\R$, write
\[
 \langle y\rangle=y-\lfloor y\rfloor\in[0,1)
\]
for the fractional part of $y$. At each integer, $\tfrac12-\langle y\rangle$
jumps from its left limit $-1/2$ to $1/2$, in agreement with the
right-continuity of the distribution function of $W_n$.

\newpage
\noindent
To describe the smooth correction, define
\begin{equation}\label{eq:theta}
 \lambda=\frac{20\sqrt3}{\pi}-\frac{108}{\pi^2},\qquad
 \vartheta_n=\frac{\E[(T_n-\E T_n)^3]}{6\Var(T_n)},\qquad
 \vartheta=\frac{\lambda}{6\nu}.
\end{equation}
For $a\in\R$ put
\begin{equation}\label{eq:Kdef}
       K(a)=\frac{1/2+|\vartheta-a|}{\sqrt{2\pi\nu}},\qquad K_0=K(0).
\end{equation}

\begin{theorem}[Lattice correction and exact coefficient]\label{th:edge}
We have $\vartheta_n\to\vartheta$ and, uniformly for $x\in\R$,
\begin{equation}\label{eq:edge}
\begin{split}
 \Pp(W_n\le x)=\Phi(x)
 &+\frac{\phi(x)}{\sigma_n}
 \left[\frac12-\langle\E T_n+\sigma_n x\rangle+\vartheta_n(1-x^2)\right]\\
 &+O\big((\log n)^{-1}\big).
\end{split}
\end{equation}
The local expansion \eqref{eq:locedge} has uniform error
$O((\log n)^{-3/2})$. For the true mean and variance,
\[
 \DK(W_n,Z)=\frac{1/2+|\vartheta_n|}{\sqrt{2\pi}\,\sigma_n}
                 +O((\log n)^{-1})\ \sim\ \frac{K_0}{\sqrt{\log n}} .
\]
More precisely, for every fixed $a\in\R$,
\begin{equation}\label{eq:K}
 \DK\left(\frac{T_n-\E T_n+a}{\sigma_n},Z\right)
   =\frac{K(a)}{\sqrt{\log n}}+O((\log n)^{-1}).
\end{equation}
In particular, the normalization \eqref{eq:explicit} satisfies
\[
 \DK(Y_n,Z)=\frac{K(C_E)}{\sqrt{\log n}}+O((\log n)^{-1}).
\]
\end{theorem}

\fig{saw}{saw}{Left, the signed leading error in \eqref{eq:edge} multiplied by
$\sigma_n$, illustrated with $\E T_n\in\Z$, $\sigma_n=4$ and
$\vartheta_n=\vartheta$. At each jump, the filled point gives the value
and the open point its left limit. Right, the coefficient $K(a)$ as the
centering changes from $\E T_n$ to $\E T_n-a$.}

The smooth correction shifts both sides of a jump by the same amount.
The center $\E T_n-\vartheta$ balances the limiting one-sided errors near
zero. It minimizes $K(a)$ and leaves $1/\sqrt{8\pi\nu}$, the contribution
of half the largest jump.

Qualitative scaling limits suffice for \eqref{eq:edge} and the limit $K_0$.
The power rate for the exploration controls the third cumulant to within a
bounded error, giving the remainder in~\eqref{eq:K}.

\newpage
\section{Related work}\label{sec:related}
\subsection{From logarithmic growth to exact coefficients}
\lead{The passage-time scale}
Hammersley and Welsh \cite{HW} introduced first-passage percolation and
its subadditive structure. The shape theorem of Cox and Durrett \cite{CD}
describes growth on the linear scale. At criticality the time constant
vanishes. Chayes, Chayes and Durrett \cite{CCD} identified logarithmic
growth for planar critical Bernoulli bond passage times. A path to distance
$n$ crosses order $\log n$ disjoint annuli of fixed radius ratio, each
with a positive chance of containing a barrier of unit-cost edges.

\lead{General critical distributions}
When positive times can be arbitrarily small, the behavior of $F$ near
zero matters. Zhang \cite{Zhang} exhibited critical laws with finite
passage time to infinity and others with infinite passage time. For a
positive gap above zero and a finite moment of order greater than four,
Kesten and Zhang \cite{KZ} proved a central limit theorem by revealing
successive zero-time circuits and analyzing the resulting martingale.

Damron, Lam and Wang \cite[Theorems~1.2, 1.5 and 1.6]{DLW} characterized
the relevant scales for square-lattice bond times without a gap. For example,
write $B(m)=[-m,m]^2\cap\Z^2$, $T_j^{\rm bond}=T(0,\partial B(2^j))$ and
$q_k=F^{-1}(1/2+2^{-k})$, using the left quantile. If $F(0)=1/2$ and
$\E\tau_e^s<\infty$ for some $s>1/2$, their estimates give
\begin{equation}\label{eq:dlw}
   \E T_j^{\rm bond}\asymp\sum_{k=2}^j q_k,\qquad
   \Var T_j^{\rm bond}\asymp\sum_{k=2}^j q_k^2 .
\end{equation}
Divergence of the second sum gives a central limit theorem with the
actual mean and variance. In the Bernoulli case $q_k=1$, so each sum
grows linearly in the number of scales.

\lead{From one interface to all cluster boundaries}
Schramm \cite{Sch} introduced Schramm--Loewner evolution (SLE) in his work
on loop-erased random walks and uniform spanning trees. For critical site
percolation on the triangular lattice, Smirnov \cite{Smi} proved conformal
invariance of limiting crossing probabilities and Cardy's formula.
Camia and Newman gave a detailed proof of convergence of the exploration
path to chordal $\mathrm{SLE}_6$ \cite{CNSLE}. They also proved joint
convergence of all cluster boundaries \cite{CNCLE}. The resulting nested
loop collection is the conformal loop ensemble $\mathrm{CLE}_6$.

\lead{Passage times on the triangular lattice}
After proving a law of large numbers \cite{Ylaw}, Yao \cite{Ylimit} used
the Camia--Newman full scaling limit to identify the limiting annular time
with the number of $\mathrm{CLE}_6$ loops separating the two circles.
The conformal-radius law of Schramm, Sheffield and Wilson \cite{SSW} then
gave the logarithmic coefficients in the full plane. Damron, Hanson and
Lam \cite[Theorem~1.1 and Remark~1]{DHL} extended these limits to general
critical site laws. For $I=\inf\{x>0:F(x)>1/2\}$, the almost sure coefficient
is multiplied by $I$. The mean and variance coefficients are multiplied
by $I$ and $I^2$ under first and second moment assumptions, respectively,
on the minimum of six independent site times.

For Bernoulli site FPP with $p>p_c$, Yao \cite[Theorem~2]{Ynear}
compared the time to the infinite open cluster with critical passage to the
correlation length. He also proved \cite[Theorem~1.1]{Yshape} that as
$p\uparrow p_c$ from below, the limit shape divided by the correlation
length converges in Hausdorff distance to a Euclidean disk.

At the boundary, Jiang and Yao \cite{JY} used nested half-loops to obtain
the coefficients in \eqref{eq:mean}--\eqref{eq:var}. We use their conformal-radius
transform to compute the third cumulant coefficient $\lambda$ in
Section~\ref{sec:fourier}.

\newpage
\subsection{Probability ratios and passage-time differences}\label{sec:ratios}
Binder and Richards \cite[Theorems~1.7 and~6.17]{BR} give a power rate
for convergence of the critical percolation exploration path to chordal
$\mathrm{SLE}_6$. This quantitative coupling underlies both the sharp
arm asymptotics of Du, Gao, Li and Zhuang \cite{DGLZ} and our proof of
Theorem~\ref{th:sharp}. Theorem~2.16 of \cite{DGLZ} cites the earlier
formulation in Richards's thesis \cite{Rich}. We use the capacity
parametrization of \cite{BR} up to the first hit of the inner semicircle.

\lead{Multiplying probability ratios}
Fix an admissible inner radius $r$ and a number of alternating arms $j$.
Write $b(R)=b_j(r,R)$ for their half-plane arm probability in the notation
of \cite{DGLZ}. For example, for $2\le m\le4$, their Proposition~1.4,
equation~(1.8), gives
\begin{equation}\label{eq:ratioarms}
 Q_m(mR)=Q_m(R)\big(1+O(R^{-c})\big),\qquad
 Q_m(R)=\frac{b(mR)}{b(R)} .
\end{equation}
The arm exponent $\beta_j=j(j+1)/6$ identifies the limiting ratio
$m^{-\beta_j}$. The relative errors are summable. Multiplying successive
ratios recovers the amplitude of the probability. Coupling conditioned
configurations and separating the arm endpoints give the necessary
relative precision even when the event is rare.

\lead{Adding moment increments}
Here let $f(R)$ be the mean or the variance of $T_R$. For the same
dilation our estimate \eqref{eq:drift} yields
\begin{equation}\label{eq:diffcompare}
 F_m(mR)=F_m(R)+O(R^{-\rho}),\qquad
 F_m(R)=f(mR)-f(R).
\end{equation}
The two reconstructions are
\[
 \frac{b(m^kR)}{b(R)}=\prod_{i=0}^{k-1}Q_m(m^iR),\qquad
 f(m^kR)-f(R)=\sum_{i=0}^{k-1}F_m(m^iR).
\]
More precisely, write $\alpha=\lim f(R)/\log R$. The factors
$m^{\beta_j}Q_m(m^iR)$ are $1+O((m^iR)^{-c})$, whereas the terms
$F_m(m^iR)-\alpha\log m$ are $O((m^iR)^{-\rho})$. The convergent product
determines the amplitude of $R^{\beta_j}b(R)$. The convergent sum
determines the limit of $f(R)-\alpha\log R$. Uniformity in $m$ passes
from geometric subsequences to all integer radii.

The distinction enters before the final telescoping step. We couple the
\emph{entire} crossing count for an enlarged source, so the mismatch
probability controls all levels simultaneously. We then remove the
dependence of radial increments on that source. The variance needs a
separate covariance estimate because the part saved at the source can
be correlated with the part added at the destination. Section~\ref{sec:asym}
controls this covariance by separating the two regions with blue half-circuits.

\subsection{Normal approximation for functions of independent inputs}
Shao and Zhang \cite[Theorem~2.1]{SZind} give a Berry--Esseen bound for
a function of independent random variables. Their theorem allows the
effect of replacing one input to depend on all the others. This is useful
here because a change in one annulus can alter the minimizing path far
away. In Section~\ref{sec:stein} we apply their bound to the change in
the \emph{passage time}. The geometry of the annuli lets us control this
change even when the minimizing path is not unique.

\newpage
\section{Proof strategy}\label{sec:plan}
\subsection{What a separating half-circuit does}
\noindent
A blue chain crossing a half-annulus from one side of the real axis to
the other separates the origin from a distant semicircle. Every radial
route meets the chain. Two routes may hit it at different points, but
moving between these points is free. Hence the two parts of a minimum
can be optimized separately.

\fig{split}{split}{The inner path ends at $u$ and the outer path starts
at $v$. Joining them along the blue chain realizes the sum of the two
minima. The construction works for any separating blue half-circuit.}

\fig{plan}{plan}{The three columns lead to the three main theorems. The dashed
arrow marks a second route to Theorem~\ref{th:be} through Fourier smoothing.
Continuing down the right column gives the leading coefficient.}

\lead{How the proofs fit together}
Both proofs of the upper bound for $W_n$ use order $\log n$ independent
blocks at a single mesh. A jump of size at least $c/\sigma_n$ gives the
matching lower bound against any continuous law. Theorem~\ref{th:sharp}
transfers the rate to $Y_n$. For Theorem~\ref{th:edge}, the annular limit
of Jiang and Yao identifies the limit of $\vartheta_n$ in \eqref{eq:theta}.
Comparing two meshes, as in the left column, gives its rate of convergence.

\newpage
\subsection{Three uses of separation}
\lead{1. Changing the starting set}
Enlarge the source from $0$ to a short bottom interval. A blue half-circuit
surrounding this interval makes the saving independent of the choice of
outer radius in the following pathwise sense. On a fixed coloring, the
same saving occurs for both targets beyond the cut. It therefore cancels
in a radial difference. For a variance difference, a covariance survives.
Two additional cuts let us approximate its arguments by functions of
disjoint sets of sites.

The enlarged-source cost has the law of an alternating boundary-visit
count. Run the exploration in a larger half-disk and stop at the inner
semicircle. Coupling two meshes to the same continuum path brings the
explorations close. A path can come close to a side and turn away without
touching it. Such a missed contact forces three disjoint arms in a
half-annulus. Their probability is small enough to sum over all possible
contact locations. This preserves the whole count on one event.

\lead{2. Changing one annulus}
Divide the half-disk at radii in geometric progression and resample
one annular block. A blue cut on
each side makes the change in the minimum a function of the intervening
blocks alone. The distance in blocks to the nearest such cuts has an
exponential tail. For replacements $k$ blocks apart, we use disjoint
windows of radius $\lfloor k/3\rfloor$. Uniform fourth moments then give
exponential decay of the covariances between the products of differences
in the Shao--Zhang bound. These covariances are summable.

\fig{shields}{local}{Only the band between the dashed arcs is resampled.
The two dark blue half-circuits are present in both configurations.
The optimizing routes may change their contact points on either cut.
Only the cost between the cuts contributes to the difference.}

\lead{3. Conditioning on the last successful block}
The cost of reaching the last blue half-circuit and that of the next
crossing can both depend on its block. Conditioning on the configuration
of this block gives a recurrence that controls the cumulant generating
function in a fixed complex disk. The resulting small-frequency estimate
and Fourier smoothing prove the upper bound again. To obtain the finer
expansion, we also control the other frequencies. Separated triples of
blocks allow a unit change in the passage time, and Fourier inversion
then recovers the sizes and locations of the jumps.

\newpage
\section{Passage times and blue half-circuits}\label{sec:geo}
\subsection{The two ends of the target arc}
Use the lattice and endpoint convention of Section~\ref{sec:intro}. For $E,F\subset U$
write
\begin{equation}\label{eq:defT}
 T_U(E,F)=\min_{\substack{\gamma=(x_0,\ldots,x_k)\subset U\\
                         x_0\in E,\ x_k\in F,\ x_i\sim x_{i+1}}}
             \ \sum_{i=0}^k \tau(x_i),\qquad
 T_R=T_{D_R}(\{0\},\Gamma_R).
\end{equation}
Loop erasure allows restriction to simple paths. Radii in discrete objects
are rounded down. For a product such as $mR$ we round only after multiplying.
In particular $D_R=D_{\lfloor R\rfloor}$. The outside hexagons specify
the target but are never charged.
\fig{model}{model}{In $D_{10}$ the marked path pays for exactly two red cells.
The inset labels cells by the horizontal coordinate of their centers.
The exterior cell below $9.5$ touches both bottom cells $9$ and $10$,
so $9$ is a permissible terminal. The exterior cell is never charged.}

\lead{The boundary edges}
Write $O_R$ for the boundary edges incident to $\Delta_oD_R$.
For $j\in\Z$, let $v_j=j-i/\sqrt3$ be the bottom vertex of the hexagon
centered at $j$. For integral $R\ge3$, $O_R$ runs from $v_{R-1}$ around
the top to $v_{1-R}$.
Indeed, every exposed edge facing an upper-half-plane cell outside $D_R$
belongs to the target. Its inside cell meets the disk and reaches outside
the circle on that edge. On the bottom row only the two cells centered at
$\pm R$ meet the semicircle. Their exterior neighbors below the row
contribute their \emph{entire} chains of incident boundary edges, as in the
inset. This gives the stated endpoints and accounts for all of $\Gamma_R$.

\lead{Tangencies}
No outside cell just touches an integral circle. A vertex has squared
modulus in $\Z+1/3$. For an edge tangency rotate the edge to vertical
by a multiple of $\pi/3$. Its midpoint height lies in $(\sqrt3/2)\Z$
and its half-length is $1/(2\sqrt3)$. The tangency would be on the real
axis with abscissa in $\Z+1/2$, impossible at an integral radius.

\lead{Connectivity and approximation}
Every selected cell meets the open upper half-disk.
Segments in this disk give connectivity. Each excluded upper cell can
be moved outward repeatedly along the lattice direction closest to its
radius, with nonnegative vertical component. This increases the modulus
of every point of the cell. Hence there are no holes, and trivalence rules
out boundary pinches. The arc $O_R$ has bounded Hausdorff distance from
the semicircle, as is seen by taking first exits along radial rays.

\newpage
\subsection{Two auxiliary passage times}
For $1\le r<R$ write $A(r,R)=D_R\setminus D_r$. Let $J(r,R)$ consist of
the sites of $A(r,R)$ with a neighbor in $D_r$. Define
\begin{equation}\label{eq:defH}
 H(r,R)=T_{A(r,R)}\big(J(r,R),\,\Gamma_R\cap A(r,R)\big).
\end{equation}
The path for $H$ stays outside the smaller disk. We use this definition
only for nonempty annuli with the indicated terminals.
For $1\le r\le R/8$ let $I_r$ be the bottom boundary arc from
$v_{-\lfloor r\rfloor}$ to $v_0$. Let $E_r$ consist of the inside cells
incident to its edges. The enlarged-source cost is
\begin{equation}\label{eq:defS}
 S(r,R)=T_{D_R}(E_r,\Gamma_R),\qquad 0\le S(r,R)\le T_R .
\end{equation}
Only $S$ allows visits to $D_r$. Both costs include the endpoint sites.

\subsection{Separation and rough tails}
A blue half-circuit is a simple blue chain joining the two bottom sides
of a half-annulus. Draw it through centers and extend both ends to bottom
boundary edges. This gives a crosscut. Every radial path meets a site of
the chain by planarity of the graph of centers.
If such a chain $\cC$ separates $E$ from $F$, then
\begin{equation}\label{eq:split}
 T(E,F)=T_{\rm in}(E,\cC)+T_{\rm out}(\cC,F).
\end{equation}
Both regions contain $\cC$. First and last contact give the lower bound.
Conversely, join the endpoints of two minimizing paths along $\cC$ for free.
If only the inner boundary changes, the part beyond a common cut stays
the same. The analogous statement holds with inside and outside reversed.

The Russo--Seymour--Welsh (RSW) estimate gives a uniform positive chance
of such a chain in a fixed-ratio half-annulus. Using disjoint bands gives
constants $C,\chi>0$ such that, for $s\ge8r$,
\begin{equation}\label{eq:RSW}
 \Pp\{A(r,s)\text{ contains no blue separating half-circuit}\}
 \le C(r/s)^\chi .
\end{equation}
We also have, with $K,c,C>0$,
\begin{align}
 \Pp\{H(r,R)>t\}&\le C e^{-ct} &&\big(t\ge K(1+\log(R/r))\big),\label{eq:htail}\\
 \Pp\{T_R>t\}&\le C e^{-ct} &&\big(t\ge K\log(R+2)\big).\label{eq:ctail}
\end{align}
Appendix~\ref{sec:elem} proves both estimates by joining crossings on
overlapping scales. Integrating the tails gives, for each fixed $p\ge1$,
\begin{equation}\label{eq:rough}
 \norm{H(r,R)}p\le C_p(1+\log(R/r)),\qquad
 \norm{T_R}p+\norm{S(r,R)}p\le C_p\log(R+2).
\end{equation}
Here $\|U\|_p=(\E|U|^p)^{1/p}$ and constants may change from line to line.

\newpage
\section{Encoding the whole passage time}\label{sec:code}
\subsection{Four arcs and an exploration}
To compare two meshes we need a statistic determined by a single exploration
path. In $D_R$ write the boundary arcs in cyclic order as $I,B,O,A$,
where $I=I_r$ and $O=O_R$. Thus $A$ lies to the left of $I$ and $B$ to
its right. The four marks on the bottom are $v_{1-\lfloor R\rfloor}$,
$v_{-\lfloor r\rfloor}$, $v_0$ and $v_{\lfloor R\rfloor-1}$.
Each mark is a vertex with two exterior cells. A chain of boundary edges
incident to a single exterior cell is never split.

Color the exterior cells on $I\cup A$ blue and those on $B\cup O$ red.
The inside cells retain their independent fair colors. From $v_0$ follow
the interface on hexagon edges with blue on the left and red on the right,
stopping at the first vertex of the closed arc $O$. Define $N(r,R)$ to be
the length of the longest alternating list $A,B,A,B,\ldots$ visited in this
order up to and including that instant. The starting contact with $B$
contributes nothing. Greedily recording the first available visit to the
next required side gives the same number.
At a trivalent vertex the edges separating unlike colors have degree
zero or two, apart from the boundary color changes. Thus the path is
simple and would end at the $O,A$ mark if continued without stopping.

At a boundary vertex where the exploration enters or leaves a side by
an interior edge, both incident inside cells touch that side. At a convex
mark both available edges are boundary edges. A first hit at an endpoint
of $O$ thus comes along a side already visited. Including the stopping
vertex creates no extra letter.

\fig{visits}{visits}{One coloring of $D_{17}$ with $r=2$. The left panel
follows cell centers. The right panel follows cell edges, starting at $v_0$.
The two integers differ on this coloring. The assertion below is a
distributional identity.}

\begin{prop}[Counting identity]\label{prop:code}
For the above endpoint convention,
\begin{equation}\label{eq:count}
                  S(r,R)\ \stackrel{\rm law}{=}\ N(r,R).
\end{equation}
\end{prop}

\newpage
\lead{Passage levels}
Draw an $A$--$B$ path through the centers of its cells, extending each
end to the midpoint of an incident boundary edge on the appropriate side.
This gives a crosscut. Disjoint paths are ordered from $I$ to $O$.
By planar separation, $j$ disjoint red crosscuts force $S\ge j$.
For the converse suppose $S\ge j$ and put $d(v)=T_{D_R}(E_r,\{v\})$.
For $1\le k\le j$, a path from $I$ to $O$ first reaches $\{d\ge k\}$
at a red cell with $d=k$. Indeed $d(v)\le d(u)+\tau(v)$ across an edge,
and $d(v)\le\tau(v)$ at a source cell. These $j$ separating sets are disjoint.

The Hex crossing alternative says that a set of cells meeting every
$I$--$O$ path contains an $A$--$B$ path. To see it, color the set and the
external sides $A,B$ dark, and the complement and $I,O$ light. Trace the
interface from the $I,B$ corner. The trivalent vertices force an exit at
another color change. Following the adjacent cells gives either a dark
$B$--$A$ chain or a light $I$--$O$ chain. The latter is excluded here.
Applying this to each level proves the converse. The inside terminal cells
are included throughout.

\subsection{Ordered crossings and contacts}
We give the details for our arcs, in the spirit of the exploration
criterion in \cite[Lemma~4.3]{DGLZ}. An ordered word of colors means that
there are disjoint $A$--$B$ paths of the specified colors in order from
$I$ to $O$.

\fig{word}{word}{The disk drawn as a rectangle. On the left, three red
paths force three payments. On the right, paths of colors red, blue,
red force visits to $A,B,A$ in order. The two word events have equal probability by
Section~\ref{sec:codeflip}.}

\lead{From paths to visits}
An interface going from $v_0$ to $O$ must pass each of these crosscuts.
It cannot run through a cell center or cross a shared edge of two cells
of the same color. It can therefore cross a red crosscut only at the
$A$ endpoint, where the exterior is blue. Similarly a blue crosscut forces
a contact on $B$. The order of the crosscuts forces the order of these
contacts. An alternating word of length $j$ starting with red thus
implies $N\ge j$.

\newpage
\lead{From visits to paths}
For each successive counted visit keep the excursion from the last visit
to the preceding side, using $B$ as the initial side. Its open part avoids
both $A$ and $B$, and it precedes the first hit of $O$. The first excursion
can run along $I$. Attach a thin exterior collar to $I$, with the same
endpoints, so that these edges are interior to the enlarged topological
disk. This device changes no cells or colors. The excursions are disjoint crosscuts of that disk. At each counted
contact the interface must use at least one side edge before it can
leave again, since at most one edge points into the disk. Consecutive
excursions therefore have distinct endpoints. Their order follows from
simplicity, since the remaining path must reach $O$ without recrossing a
previous excursion. Every unused
point of $I$ belongs to the lower side of the first excursion, since it
can be joined to the new bottom edge through the collar.

Along the side of a $B$--$A$ excursion facing $O$ the incident cells are
red. Consecutive such cells agree or share an edge, by trivalence, and
the end cells touch $B$ and $A$. They are inside cells, including along
$I$, whose exterior is blue. For an $A$--$B$ excursion the corresponding
cells are blue. These later excursions lie beyond the first crosscut and
cannot return to $I$. Erasing repetitions gives a crossing in each strip
between successive excursions, with the last strip ending at $O$.
A cell interior cannot straddle an excursion of hexagon edges, so the
crossings are disjoint.

\subsection{Why the color word can be changed}\label{sec:codeflip}
Fix a color. Give each simple crossing one boundary edge at each end,
as above. Order the resulting crosscuts by inclusion of the open regions
between them and $I$. If there is a crossing of the chosen color, there
is a unique lowest one in this order.

Superimpose two crossings. In the complement of their union, take the
component next to $I$. Trace its upper boundary from $A$ to $B$, removing
retraced edges and loops. It is an $A$--$B$ crossing lying on or below
both. The graph of centers with terminal segments is planar. A switch can
occur only at a shared vertex, so the color is preserved. Iterating over the finite family gives a least
crosscut. Its lower region determines the crosscut, proving uniqueness.

For a proposed crossing $P$ the event that it is lowest is determined by
its sites and all sites with centers below it. Indeed a competitor not
lying on or above $P$ would give, by the same construction, a strictly
lower crossing using only these sites. Conditional on this information
the other sites are independent fair colors. Every ordered family starting
with the chosen color may replace its first member by $P$. The later
crossings remain above $P$ and disjoint from it, since they lie strictly
above the original first member.

Repeat in the upper strip, retaining the original terminal edges on $A,B$
and deleting the vertices of $P$. The same lower-envelope argument works
in this embedded subgraph, even if there are no remaining crossings.
Induct on word length. A global flip aligns the first colors of any two
words of equal length. Condition on the first lowest crossing and its
lower region, then apply the induction hypothesis to the two suffixes.
This proves the half-plane color-switching rule of
\cite[Remark~2.5]{DGLZ}. In particular the all-red word and the alternating
word starting with red have equal probability. By the two crossing
characterizations, for every integer $j\ge1$,
\[
   \Pp\big(S(r,R)\ge j\big)=\Pp\big(N(r,R)\ge j\big).
\]
This proves Proposition~\ref{prop:code}. \hfill$\square$

\newpage
\section{Comparing two meshes}\label{sec:couple}
\subsection{Coupling up to the first hit of the inner semicircle}\label{sec:external}
Write $U_j=\{z\in\HH:|z|<j\}$ for $j=1,2$. Run chordal $\mathrm{SLE}_6$ in $U_2$
from $a=0$ to $b=-2$, and denote its trace by $\gamma$. For mesh $\eta=1/L$
let $\gamma_\eta$ be the full critical exploration in an inner approximation
of $U_2$, with the bottom interval $[b,a]$ wired blue and the remaining
boundary red. We translate the first free row to the real axis as in
Section~\ref{sec:fit}.

\begin{center}
\begin{minipage}{\linewidth}
\centering\includegraphics[width=.83\linewidth]{extension.pdf}
\captionof{figure}{The count stops at the first hit of the inner semicircle.
The dashed continuation leads to the chordal target $b$. The two boundary
colors specify the wiring of the outer half-disk.}\label{fig:ext}
\end{minipage}
\end{center}

Parameterize the curves by half-plane capacity in their respective
uniformizing charts. Let $\tau_\eta$ be the first time $\gamma_\eta$ reaches
a vertex of $\eta O_L$. Until then the discrete path stays within $O(\eta)$
of $K_1=\overline{U_1}$.

\begin{lemma}[Stopped chordal coupling]\label{lem:couple}
There are $u,a_0,C>0$ such that for all sufficiently large integers $L$
one can couple the full curves so that
\begin{equation*}\tag{Q}\label{eq:Q}
 \Pp\!\left(\sup_{0\le t\le\tau_\eta}
       |\gamma_\eta(t)-\gamma(t)|> C\eta^u\right)\le C\eta^{a_0}.
\end{equation*}
\end{lemma}

\begin{proof}
The map $\varphi(z)=8z/(2+z)^2=1-((2-z)/(2+z))^2$ takes $(U_2,0,-2)$
onto $(\HH,0,\infty)$. Its inverse in the disk chart is $1/2$-H\"older by
the square-root behavior at the corners. Both marks are accessible prime
ends. Binder and Richards \cite[Theorems~1.7 and~6.17]{BR} therefore
give \Qref\ with $\tau_\eta$ replaced by
\[
 T_\rho=T\wedge\inf\{t:d_*(\varphi(\gamma(t)),\infty)\le\rho\},
\]
where $d_*$ is the distance induced by the Cayley map. We use their
estimate in physical distance and absorb the $O(\eta)$ translation by
taking $u<1$. On the good event the two paths stay within $C\eta^u$.

Fix $M>\max_{K_1}|\varphi|$, $T\ge1$ with $2T>M^2$, and
$0<\rho<1$ smaller than the $d_*$-distance from
$\{w\in\overline{\HH}:|w|\le M\}$ to infinity. On the good event,
if $\tau_\eta\ge T_\rho$, then $\gamma[0,T_\rho]$ stays within
$O(\eta+\eta^u)$ of $K_1$. Its image therefore stays in $|w|<M$ for
all large $L$. This rules out the proximity cutoff, so $T_\rho=T$.
The filled hull of the image is contained in the closed half-disk of
radius $M$, of capacity $M^2$ by $w\mapsto w+M^2/w$. Monotonicity would
give $2T\le M^2$, a contradiction. Hence $\tau_\eta<T_\rho$ on the
good event.
\end{proof}

\newpage
\subsection{The lattice approximation and the two meshes}\label{sec:fit}
\lead{An inner approximation}
Use the hexagons of $D_J$ from Section~\ref{sec:geo} as free cells, where $J=2L-10$.
Scale by $\eta$ and translate by $3i\eta$. Add one layer of adjacent exterior
hexagons. Color the layer blue along the bottom from $v_{1-J}$ to $v_0$
and red along the complementary arc, with the same scaling and translation.
These marks are within $O(\eta)$ of $-2$ and $0$, respectively. Each is
incident to one free cell and one wired cell of each color. The two wired
chains are connected, since consecutive exterior cells along an arc
coincide or share an edge. Exchanging the two color names gives the
orientation in \cite[Section~6.1.2]{BR}.

The geometric domain includes the wired layer. At each switch open the
common edge of the two wired cells as a slit from the lower boundary to
the mark. The marks are then boundary tips and all other vertices of the
exploration are interior. This convention leaves the colors and the
exploration unchanged. The translation and the ten mesh units of radial
clearance put even the wired layer inside $U_2$.

Every point of the geometric boundary can be joined to $\partial U_2$
outside the discrete domain within distance $O(\eta)$. At a slit, follow it
down to the outer edge. Along the bottom, descend through the missing cells.
Elsewhere enter an adjacent
missing cell and follow the outward lattice direction closest to its radius
in the untranslated coordinates. The cell and its neighbors remain outside
$D_J$ under these steps, since their distances from the center increase.
On the bottom row the direction is horizontal and lower neighbors remain
below the free rows. The projected radial increase is bounded below by a
fixed multiple of $\eta$, so only boundedly many steps are needed. This also
rules out holes. Small circular crosscuts about $0$ and $-2$ of radius
$C\eta$ separate the respective marks from the fixed conformal basepoint.
The domain contains every fixed compact subset of $U_2$ for large $L$.
Since each face has diameter $O(\eta)$, the conditions of
\cite[Definition~1.4]{BR} hold up to a constant factor in the mesh.

\lead{Agreement before the first hit}
Undo the translation and use the same colors in $\eta D_L$ for the two
explorations at this mesh. Every boundary query before the first vertex of
$\eta O_L$ sees the same bottom wiring. No earlier step queries across
$\eta O_L$. The incoming edge at that vertex is therefore the same, and
the outgoing edge plays no role. In particular the discrete count agrees
exactly with the one in Section~\ref{sec:code}.

\begin{prop}[Uniform comparison of the entire count]\label{prop:tv}
There exist $\epsilon_0,a>0$ such that, uniformly for $2\le m\le4$ and
$R^{1-\epsilon_0}\le r\le R/8$,
\begin{equation}\label{eq:tv}
 \DTV\big(\law(S(r,R)),\law(S(mr,mR))\big)\le C R^{-a}.
\end{equation}
Here $\DTV(P,Q)=\sup_B|P(B)-Q(B)|$.
\end{prop}

\lead{Coupling the two meshes}
Use $\eta=1/\lfloor R\rfloor$ and $\eta'=1/\lfloor mR\rfloor$.
Sample the two discrete paths conditionally independently given the same
$\gamma$ in Lemma~\ref{lem:couple}. By \Qref\ and the triangle inequality,
except with probability $O(\eta^{a_0})$,
\begin{equation}\label{eq:paired}
 \sup_{0\le t\le\tau_\eta\wedge\tau_{\eta'}}
   |\gamma_\eta(t)-\gamma_{\eta'}(t)|\le h,\qquad h=2C\eta^u.
\end{equation}
The common interval ends at the earlier discrete hit. We next check that
the later path cannot add another letter, except on an event of small
probability.
\newpage
\noindent
Set $s_0=\lfloor r\rfloor/\lfloor R\rfloor$. The counting sides approximate
$[-1,-s_0]$ and $[0,1]$, and the stopping arc approximates the unit
semicircle. The location errors on either mesh are $O(\eta)$ uniformly
in $m$, by Section~\ref{sec:geo}. Take $\delta=\eta^v$ so that
$\eta\ll h\ll\delta\ll s_0$. The exponents are fixed below.

\subsection{Marks and local visits}
\lead{Avoiding the marks}
On each path stopped at its own target exclude approach within $20\delta$ of $-s_0,-1,1$,
and return within $20\delta$ of the start after exiting the ball of radius
$s_0/4$ about $0$. The total probability lost is at most
\begin{equation}\label{eq:marks}
                    C\{(\delta/s_0)^\xi+\delta^\xi\}
\end{equation}
for some $\xi>0$. In a neighborhood of $-s_0$ the exterior bottom cells
are all blue. A nearby interface edge has a red side connected along
the exploration to the red boundary, forcing an interior arm of length
at least $s_0/4$ from that neighborhood. At $\pm1$ the same reasoning
uses a fixed outer radius and the color opposite to the local boundary.
RSW gives a power bound for each one-arm event by placing independent
blocking half-circuits in separated bands.

For the start, use a blue half-circuit at distances between $40\delta$
and $s_0/8$. Draw it through cell centers and extend it to adjacent exterior
cells, blue on the left and red on the right. This transversal has just
one edge between unlike colors, the last edge on the right.
Its central portion stays outside $B(0,20\delta)$ and inside $B(0,s_0/4)$.
An interface leaving the inner region must use the dual of the unique
unlike edge. A return inside the cut would use this same dual edge
twice, contrary to simplicity. Absence of all such
half-circuits has probability $O((\delta/s_0)^\xi)$, again by RSW.
A counted return to $B$ is preceded by an $A$ visit, so the interface
has by then left the ball of radius $s_0/4$.

\fig{windows}{miss}{A time window is one connected part of a visit to a
$\delta$-ball. A matching contact may precede or follow the indicated near
approach. If the whole excursion avoids the side, the two interface strands
force three arms between the small and large semicircles.}

\lead{The event that must be ruled out}
On each of the three limiting arcs choose an $h$-net of size $O(h^{-1})$.
Ignore centers within $10\delta$ of their endpoints, including $0$ for
the right side. Around a center $x$ consider a component in time of the
path inside $B(x,\delta)$ which enters $B(x,4h)$. A miss means that
this entire component contains no contact with the corresponding discrete
arc. Test the path stopped on $O$. At a side the ball is separated from
both endpoints of the stopped path. At $O$ test only components with
an exit strictly before the stop. This keeps both strands on the inside
of the target.

\newpage
\subsection{Three arms and preservation of the order}
In a missed window choose a time of entry into $B(x,4h)$. There is a
crossing of the band of radii $8h,\delta/2$ before that time and one
after it. Keep the last inward crossing before the visit and the first
outward crossing afterwards, so their interiors stay in the band.
These strands are disjoint by simplicity. At a bottom side they lie
above the bottom line up to a mesh error. At the stopping arc the path
is still inside the disk enlarged by $O(\eta)$, hence on the inside
of the tangent at $x$ up to the same error.

Move the bounding line outward by a few mesh units so that both strands
are strictly inside the resulting half-plane. Between the two circles
its intersection with the band is a topological rectangle. Two disjoint
radial strands divide it into three strips. Along either side of a strand
the incident cells of that color form a chain, by trivalence. Since the
strands have opposite orientations, the two outer strips supply arms of
one color and the middle strip supplies an arm of the other. To see this,
orient the rectangle with increasing radius upwards. One strand runs
down and the other up, each with blue on its left. Restrict
these chains to radii $10h,\delta/3$ to avoid the ends of the strands.
Cells in different strips are distinct, since no strand crosses a cell
interior. At a bottom side a wired neighbor along a strand would itself give
a contact. At $O$ all the cells are free, since the part of the large domain near this arc is unwired.
In particular, it is the entire excursion that must miss the arc. A test
of only the future after the close approach would give no such control
on the incoming strand.

The uniform half-plane estimate of
Lemma~\ref{lem:arm} bounds the probability at a given center by
$C(h/\delta)^{1+\zeta}$ for some $\zeta>0$. The arm event already covers
\emph{existence} of a missed excursion there. Summing over centers and
both meshes costs at most
\begin{equation}\label{eq:windows}
             C h^{-1}(h/\delta)^{1+\zeta}
               = C h^\zeta\delta^{-(1+\zeta)}.
\end{equation}

\lead{Comparing the stops}
At the earlier hit in \eqref{eq:paired}, take a nearest net point to the hitting location. The other path is within $4h$ of this point by \eqref{eq:paired} and the $O(\eta)$ mesh error.
If it has not yet stopped, it must hit its own arc by the time it leaves
that $\delta$-ball. Otherwise the component would be a miss. By the
exclusion at $\pm1$ this ball avoids the bottom. Thus the later path
adds no letter in the extra time, and both lists are complete by the
earlier stop.

\lead{Comparing the words}
Take a longest alternating list on either path. Its visits precede the
earlier stop, and each lies away from the excluded marks. At the matching
time the other path enters the $4h$-ball of a net point on the same side.
The corresponding time component inside the $\delta$-ball closes before
its stop and contains a genuine visit. The balls for \emph{consecutive}
letters are disjoint, since the sides are separated by $s_0-O(\eta)$.
Their time components are thus ordered, even if the paths return to
the same ball later. Choosing one visit from each produces the same
alternating list. Reversing the comparison gives equal counts.

The probability of any failure is at most
\[
 C\big\{\eta^{a_0}+(\delta/s_0)^\xi+\delta^\xi+
                   h^\zeta\delta^{-(1+\zeta)}\big\}.
\]
Choose $0<v<u\zeta/(1+\zeta)$, then $0<\epsilon_0<v/2$. Since
$s_0\ge\eta^{\epsilon_0}/2$ for large $R$, this is $O(R^{-a})$ for some
$a>0$. The coupling inequality and \eqref{eq:count} prove
Proposition~\ref{prop:tv}. \hfill$\square$

\newpage
\section{Constant corrections by summing increments}\label{sec:asym}
\subsection{Removing the dependence on the source}
Use the same coloring for all passage times. Let $2\le s\le4$ and
$1\le r\le R/8$. For any statistic $\mathcal T$ set
\[
 {\cal E}_{\mathcal T}=\mathcal T(T_{sR})-\mathcal T(T_R)
     -\mathcal T(S(r,sR))+\mathcal T(S(r,R)).
\]
This measures how much changing the source alters an increment in the
outer radius. Let $\mathcal T_1(X)=\E X$, $\mathcal T_2(X)=\Var X$ and
$\mathcal T_3(X)=\E[(X-\E X)^3]$. The third statistic is needed only
for the refined error in Theorem~\ref{th:edge}.

\begin{lemma}[Changing the source]\label{lem:source}
There is $\beta>0$ such that, with $h_R=\log(R+2)$,
\begin{equation}\label{eq:errors}
 |{\cal E}_{\mathcal T_j}|\le C h_R^j (r/R)^\beta,\qquad 1\le j\le3.
\end{equation}

\end{lemma}
\noindent
The estimates are uniform in $s$. They require only crossing
bounds. The quantitative \mbox{comparison} of meshes enters later, when we
use the same dilation at two starting radii.

\lead{Proof for the mean and variance}
Put $U=S(r,R)$, $V=S(r,sR)$ and
\[
 W=T_R-U,\qquad J=V-U,\qquad
 \Xi=T_{sR}-V-W .
\]
Thus $T_R=U+W$, $T_{sR}=V+W+\Xi$. A blue half-circuit between
$2r$ and $R/2$ forces $\Xi=0$ by \eqref{eq:split}. Equations
\eqref{eq:RSW} and \eqref{eq:rough} give
$|\E\Xi|\le C h_R(r/R)^{\chi/2}$. Expanding the two variances gives
\begin{equation}\label{eq:covmain}
 {\cal E}_{\mathcal T_2}
 =2\Cov(W,J)+\Var\Xi+2\Cov(V+W,\Xi).
\end{equation}

\fig{variance}{variance}{To estimate $\Cov(W,J)$ we use $W_0$ on the
left and $J_0$ on the right. They are unconditionally independent. The
two half-circuits justify replacing one difference at a time. Distances
along the axis indicate order only.}

For $R/r$ large take $u=\lfloor\sqrt{rR}\rfloor$ and put
\[
 W_0=T_u-S(r,u),\qquad
 J_0=H(2u,sR)-H(2u,R).
\]
These variables read disjoint regions. A blue cut between $2r$ and $u/2$
gives $W=W_0$, since the cost beyond this cut cancels in both differences.
One between $4u$ and $R/2$ gives $J=J_0$ and $\Xi=0$, since the cost
before this cut cancels for either starting set. On a failure event $B$
we use $\|X\ind_B\|_2\le\|X\|_4\Pp(B)^{1/4}$. This gives
\begin{equation}\label{eq:covfail}
 \|W-W_0\|_2+\|J-J_0\|_2+\|\Xi\|_2
 \le C h_R\big[(r/u)^{\chi/4}+(u/R)^{\chi/4}\big].
\end{equation}
Since $\Cov(W_0,J_0)=0$, write $\Cov(W,J)$ as
$\Cov(W-W_0,J)+\Cov(W_0,J-J_0)$. Cauchy--Schwarz in \eqref{eq:covmain}
proves \eqref{eq:errors} for $j=2$ with exponent $\chi/8$.

\newpage
\subsection{The mixed third moment}
\lead{Proof for the third cumulant}
For a random variable $X$ write $\bar X=X-\E X$.
Set $[X,Y,Z]=\E(\bar X\bar Y\bar Z)$. This trilinear expression vanishes
when one argument is independent of the other two jointly. After discarding
terms involving $\Xi$, the third-order difference is
\begin{equation}\label{eq:thirdmix}
          6[W,J,U]+3[W,W,J]+3[W,J,J].
\end{equation}
Indeed this is the mixed difference of the cube evaluated at
$\bar U+\bar W+\bar J$, $\bar U+\bar W$, $\bar U+\bar J$, and $\bar U$.
Terms containing $\Xi$ are bounded by $C h_R^3(r/R)^{\chi/6}$.
Indeed $\|\bar\Xi\|_3\le 2\|\Xi\|_6\Pp(\Xi\ne0)^{1/6}$, and the other
two factors have $L^3$ norms at most $C h_R$ by \eqref{eq:rough}.

Let $u_i=\lfloor r(R/r)^{i/4}\rfloor$ for $1\le i\le3$.
For $R/r$ sufficiently large define
\begin{align*}
 W_*&=T_{u_1}-S(r,u_1),&
 J_*&=H(2u_3,sR)-H(2u_3,R),\\
 U_{\rm in}&=S(r,u_2),&
 U_{\rm out}&=H(2u_1,R)-H(2u_1,u_2).
\end{align*}
We use $W_*,J_*,U_{\rm in}+U_{\rm out}$ in place of $W,J,U$.
The three identities hold in the presence of blue cuts in the bands
$(2r,u_1/2)$, $(4u_3,R/2)$ and $(4u_1,u_2/2)$, respectively. For the
last identity, the same cut separates both $I_r$ and the starting set
outside $D_{2u_1}$ from both outer arcs. On taking the difference between
the costs to $R$ and to $u_2$, the two inner costs cancel separately.
This gives $U-U_{\rm in}=U_{\rm out}$.

\fig{supports}{supports}{Each bar shows which sites the variable can read,
in order of increasing radius. The two middle regions overlap. In a
product with $U_{\rm in}$ the outer difference $J_*$ is independent of
the other two factors. With $U_{\rm out}$ it is $W_*$ that is independent.
No conditioning on the existence of a cut is needed.}

The probability of any failure is at most $C(r/R)^{\chi/4}$. All three
$L^3$ replacement errors are at most $C h_R(r/R)^{\chi/24}$ by the
sixth moment bound. Centering at most doubles these norms. In
\eqref{eq:thirdmix}, $W_*$ and $J_*$ are independent. Moreover $J_*$
is independent of $(W_*,U_{\rm in})$, and $W_*$ is independent of
$(J_*,U_{\rm out})$. Thus
\[
 [W_*,J_*,U_{\rm in}]=[W_*,J_*,U_{\rm out}]
 =[W_*,W_*,J_*]=[W_*,J_*,J_*]=0.
\]
For example, by H\"older's inequality,
\[
 |[W,J,U]-[W_*,J,U]|
 \le\|\bar W-\bar W_*\|_3\|\bar J\|_3\|\bar U\|_3
 \le C h_R^3 (r/R)^{\chi/24}.
\]
Replacing the remaining factors one at a time proves \eqref{eq:errors}
with $\beta=\chi/24$.
When $R/r$ is bounded, the rough moment estimates alone suffice for all
three statistics. This finishes Lemma~\ref{lem:source}. \hfill$\square$

\newpage
\subsection{Summing the drift}
\lead{The same dilation at two radii}
Write $f(R)=\mathcal T_j(T_R)$ and
$F_s(R)=f(sR)-f(R)$. Choose $0<\epsilon<\epsilon_0/2$ and
$r=R^{1-\epsilon}$. Equation \eqref{eq:errors} reduces $F_s(R)$
to the corresponding difference for $S$. Do the same at $mR$ with source
$mr$, $2\le m\le4$. Proposition~\ref{prop:tv} applies to the two pairs
with outer radii $R,mR$ and $sR,msR$. Indeed
$r\ge(sR)^{1-\epsilon_0}$ for all large $R$, uniformly in $s$.

In a maximal coupling of either pair $Y,Y'$, the mismatch probability is
$O(R^{-a})$. By Cauchy--Schwarz,
\[
 |\E Y^k-\E (Y')^k|
 \le (\|Y\|_{2k}^k+\|Y'\|_{2k}^k)\Pp(Y\ne Y')^{1/2}
 \le C h_R^k R^{-a/2},\qquad 1\le k\le3.
\]
The same bound holds for the corresponding cumulants by expanding their
polynomials in the raw moments.

\lead{Uniform increments}
Combining the two errors gives, for some common $\rho>0$,
\begin{equation}\label{eq:drift}
 |F_s(mR)-F_s(R)|
 \le C h_R^j \big(R^{-\epsilon\beta}+R^{-a/2}\big)
 \le C' R^{-\rho},\qquad 2\le m,s\le4.
\end{equation}
Let $\alpha=\lim_{R\to\infty} f(R)/\log R$. For $j=1,2$, this limit
equals $\kappa$ and $\nu$, respectively, by \eqref{eq:JY}. For $j=3$,
Proposition~\ref{prop:pressure} below independently identifies the limit
as $\lambda$ in \eqref{eq:theta}.

Take $m=s$. The consecutive differences of
$F_s(s^i R)$ are absolutely summable, and its limit
$D_s(R)$ satisfies
\[
 |F_s(R)-D_s(R)|
 \le C\sum_{i\ge0}(s^iR)^{-\rho}
 \le \frac{C R^{-\rho}}{1-2^{-\rho}} .
\]
On the other hand, the Ces\`aro means telescope, giving
\[
 D_s(R)=\lim_{N\to\infty}
 \frac{f(s^N R)-f(R)}{N}=\alpha\log s .
\]
This identifies the limit for every starting radius, with the same error
bound for all $s\in[2,4]$. In particular
\begin{equation}\label{eq:increment}
 f(sR)-f(R)=\alpha\log s+O(R^{-\rho}).
\end{equation}

\lead{The constants}
Choose an integer $q_0$ sufficiently large. Define
\begin{equation}\label{eq:series}
 C_f=f(2^{q_0})-\alpha q_0\log2+
 \sum_{q=q_0}^{\infty}\big[f(2^{q+1})-f(2^q)-\alpha\log2\big].
\end{equation}
The tail starting at $Q$ is $O(2^{-\rho Q})$ by \eqref{eq:increment}.
The partial sum through $Q-1$, including the initial term, is
$f(2^Q)-\alpha Q\log 2$, so the choice of $q_0$ has no effect.
For any sufficiently large integer $n$, let $R=2^{\lfloor\log_2 n\rfloor-1}$.
Then $s=n/R\in[2,4)$, and one more use of \eqref{eq:increment} gives
\[
 f(n)-\alpha\log n=f(R)-\alpha\log R+O(R^{-\rho})
                     =C_f+O(n^{-\rho}).
\]
Uniformity in $s$ is what rules out a residual oscillation between
dyadic radii. This proves \eqref{eq:mean} and \eqref{eq:var}, with constants
$C_E$ and $C_V$. It also gives
\begin{equation}\label{eq:third}
 \E[(T_n-\E T_n)^3]=\lambda\log n+C_3+O(n^{-\rho})
\end{equation}
for the constant $C_3$ specified by the same series. The two lower-order
expansions do not require the third-order calculation.

This proves Theorem~\ref{th:sharp}. \hfill$\square$

\newpage
\section{Normal approximation by resampling}\label{sec:stein}
\subsection{Localizing a single replacement}
Both proofs of Theorem~\ref{th:be} start with the following blocks.
Take $n\ge8$. Put $b=8$, $d=\lceil\log_b n\rceil$, $t_i=b^i$ for $1\le i<d$ and $t_d=n$.
Let $X_1$ contain all colors in $D_{t_1}$ and $X_i$ those in
$D_{t_i}\setminus D_{t_{i-1}}$ for $2\le i\le d$. These inputs are independent.
For an interval $[l,u]\subset[1,d]$ of indices write
\begin{equation}\label{eq:window}
 F_{l,u}=\begin{cases}
  T_{t_u},& l=1,\\
  H(t_{l-1},t_u),&l>1 .
 \end{cases}
\end{equation}
It depends only on blocks $l,\ldots,u$, and $F_{1,d}=T_n$.
For $j<d$ call block $j$ successful if $A(2b^{j-1},4b^{j-1})$ contains
a blue half-circuit. The events are independent. By RSW each has probability
at least $p_0>0$. We never require a success in the last block, which
can be arbitrarily thin.

Let $X'$ be an independent copy and $X^S$ the vector obtained by replacing
$X_j$ by $X'_j$ for $j\in S$. Write $\Delta_i F=F(X)-F(X^{\{i\}})$.

\begin{lemma}[Local replacement]\label{lem:local}
For $F=T_n$ we have $\Pp(|\Delta_i F|>t)\le Ce^{-ct}$ for $t\ge0$.
For every integer $h\ge1$ there is an event $G_i(h)$ and a variable $A_i(h)$
using only $(X_j,X_j')$ with $|i-j|\le h$ such that, for fixed $p\ge1$,
\begin{equation}\label{eq:local}
 \Pp(G_i(h)^c)\le Ce^{-ch},\qquad
 A_i(h)=\ind_{G_i(h)}\Delta_i F,\qquad
 \norm{A_i(h)-\Delta_i F}p\le C_p e^{-c_p h}.
\end{equation}
\end{lemma}
\begin{proof}
Put $a=\max(1,i-h)$ and $e=\min(d,i+h)$. If $a>1$, require a success in
$[a,i-1]$. If $e<d$, require one in $[i+1,e]$. These conditions define
$G_i(h)$, with $h$ independent trials in each required direction. The
selected cuts are unchanged by replacement. Moving an endpoint to the
window boundary changes both costs by the same amount by \eqref{eq:split},
as in Figure~\ref{fig:local}. A retained endpoint needs no cut. Thus on
$G_i(h)$ we have $\Delta_iF=\Delta_iF_{a,e}$. Take
$A_i(h)=\ind_{G_i(h)}\Delta_iF_{a,e}$.

For large $t$ take $h=\lfloor\epsilon t\rfloor$ with $\epsilon>0$ small.
The window contains at most $2h+1$ blocks, so \eqref{eq:htail}--\eqref{eq:ctail}
give
\begin{equation}\label{eq:Aexpo}
 \Pp(|\Delta_iF|>t)\le \Pp(G_i(h)^c)+2\Pp(F_{a,e}>t/2)\le Ce^{-ct}.
\end{equation}
Increasing $C$ covers bounded $t$. H\"older's inequality on $G_i(h)^c$
and the resulting uniform $2p$-moment prove \eqref{eq:local}.
\end{proof}

\subsection{The fixed-order bound of Shao and Zhang}\label{sec:sz}
For a real function $F=F(X)$ of independent inputs with $\E|F|^4<\infty$
and $\sigma^2=\Var F>0$, let $S_i=\{1,\ldots,i-1\}$, with $S_1=\varnothing$.
Use the two differences
\begin{equation}\label{eq:AB}
 A_i=F(X)-F(X^{\{i\}}),\qquad B_i=F(X^{S_i})-F(X^{S_i\cup\{i\}}).
\end{equation}
Both use the pair $(X_i,X'_i)$. In $B_i$ all earlier inputs have already
been replaced. Define
\begin{equation}\label{eq:TU}
 W=\frac{F-\E F}{\sigma},\qquad
 V=\frac1{2\sigma^2}\sum_{i=1}^d A_iB_i,\qquad
 V^*=\frac1{\sigma^2}\sum_{i=1}^d A_i|B_i|.
\end{equation}
Only $B_i$ appears in absolute value. Shao and Zhang \cite[Theorem~2.1]{SZind}
give
\begin{equation}\label{eq:stein}
 \DK(W,Z)\le \E|1-\E(V\mid W)|+2\E|\E(V^*\mid W)|.
\end{equation}
\newpage
\noindent
Exchanging $X_i$ and $X'_i$ changes both signs. Thus $\E V^*=0$ and
$\E[A_iB_i]=2\E[F(X)B_i]$. Since $\sum_i B_i=F(X)-F(X')$,
we have $\E V=1$. Conditional Jensen and Cauchy--Schwarz give the
convenient bound $\DK(W,Z)\le\sqrt{\Var V}+2\sqrt{\Var V^*}$.

\subsection{Summing the covariances}\label{sec:normalproof}
\noindent
Take $F=T_n$. The vector $(X'_1,\ldots,X'_{i-1},X_i,\ldots,X_d)$
has the law of $X$ and is independent of $X'_i$. The localization in
Lemma~\ref{lem:local} therefore applies to both $A_i$ and $B_i$. Denote
the localized differences by $A_i(h)$ and $B_i(h)$. They depend only on
the same window of pairs $(X_j,X'_j)$, and all four variables have
uniformly bounded fourth moments.

For either $P_i=A_i B_i$ or $P_i=A_i |B_i|$, form $P_i(h)$ by replacing
both factors by their local versions. By H\"older's inequality and
$||x|-|y||\le |x-y|$,
\begin{align}
 \norm{P_i-P_i(h)}2
 &\le \norm{A_i-A_i(h)}4\norm{B_i}4+
        \norm{A_i(h)}4\norm{B_i-B_i(h)}4 \notag\\
 &\le C e^{-ch},\qquad \norm{P_i}2+\norm{P_i(h)}2\le C .\label{eq:P}
\end{align}
For $|i-j|\ge3$, choose $h=\lfloor |i-j|/3\rfloor$. The two windows
are disjoint, so $P_i(h)$ and $P_j(h)$ are independent. Adding and
subtracting them in the covariance gives
\begin{equation}\label{eq:Pcov}
 |\Cov(P_i,P_j)|
 \le \norm{P_i-P_i(h)}2\norm{P_j}2
   +\norm{P_i(h)}2\norm{P_j-P_j(h)}2
 \le Ce^{-c|i-j|}.
\end{equation}
This also covers nearby pairs by increasing $C$. At most $2d$ ordered
pairs occur at each distance. Thus $\Var(\sum_i P_i)\le Cd$ for either
product. Equations \eqref{eq:TU}--\eqref{eq:stein} give
\[
 \DK(W_n,Z)\le C\sqrt d/\Var(T_n)\le C'/\sqrt{\log n}
\]
by \eqref{eq:JY} or Appendix~\ref{sec:elem}. The pairwise choice of $h$ preserves exponential decay.

\lead{A matching lower bound}
For any integer-valued $Y$ of mean $m$ and standard deviation $s>0$,
Chebyshev's inequality places mass at least $3/4$ on at most $4s+2$
integers in $[m-2s,m+2s]$. The largest jump is at least $3/(16s+8)$.
A continuous distribution function $G$ has the same value on the two
sides of the jump in the limit. Consequently, for every $a>0$ and $b'\in\R$,
\begin{equation}\label{eq:jump}
 \sup_x|\Pp(aY+b'\le x)-G(x)|\ge\frac{3}{32s+16}.
\end{equation}
For $Y=T_n$ this gives the lower bound for both $W_n$ and $Y_n$.
\lead{Changing the center and scale}
Write $t=\log n$. For $1/2\le r\le2$,
\[
 \sup_x|\Phi((x-s)/r)-\Phi(x)|\le C(|r-1|+|s|),
\]
by boundedness of $\phi(x)$ and $x\phi(x)$. By \eqref{eq:mean}--\eqref{eq:var},
$Y_n=rW_n+s$, where
\[
 r=\sqrt{\Var(T_n)/(\nu t)}=1+O(t^{-1}),\qquad
 s=(\E T_n-\kappa t)/\sqrt{\nu t}=O(t^{-1/2}).
\]
Evaluating the distribution function of $W_n$ at $(x-s)/r$ gives
\[
 \DK(Y_n,Z)\le\DK(W_n,Z)+C(|r-1|+|s|)\le C'/\sqrt{t}.
\]
This completes the first proof of Theorem~\ref{th:be}. \hfill$\square$

\newpage
\section{Fourier analysis and the leading error}\label{sec:fourier}
\subsection{A uniform analytic estimate}\label{sec:analytic}
We give the second proof of Theorem~\ref{th:be} and then prove
Theorem~\ref{th:edge}. We use the blocks in Section~\ref{sec:stein}
but no resampling inequality. Write
$H_n(z)=\log\E e^{zT_n}$, taking the branch with $H_n(0)=0$.
The derivatives at zero are the cumulants of the cost. Individual
moment bounds for $T_n$ would allow the domain of this logarithm to
shrink with $n$. We need one disk on which the moment generating functions
of \emph{all} the costs are nonzero.

\begin{lemma}\label{lem:analytic}
There is a fixed $r_0>0$ such that $H_n$ is analytic for $|z|<r_0$ and
$|H_n(z)|\le C d |z|$ there, uniformly for $n\ge8$.
\end{lemma}
\begin{proof}
For $1\le j<d$, denote the success event of block $j$ by $G_j$.
On $G_j$ select a blue half-circuit $\cC_j$ by a deterministic rule using
only $X_j$. Let $L_j$ be the passage time from $0$ to $\cC_j$ in $D_{t_j}$.
Declare $G_d$ certain and set $L_d=T_n$. Introduce also a deterministic
block $X_0$ with $G_0$ certain and $L_0=0$.
Write $p_i=\Pp(G_i)\ge p>0$ and $\law_i=\law(X_i\mid G_i)$.

On $G_i\cap G_j$ with $0\le i<j\le d$, splitting at $\cC_i$ gives
\begin{equation}\label{eq:reward}
 L_j=L_i+D_{ij},\qquad
 0\le D_{ij}\le F_{\max(1,i),j}.
\end{equation}
Here $D_{ij}$ reads only $X_i,\ldots,X_j$. For $i=0$ it is simply $L_j$.
For $i>0$ it is the cost from the first cut to the second, or to the
target when $j=d$. A minimizing path for $F_{\max(1,i),j}$ starts on
the inner side of the first cut if $i>0$ and reaches the outer side of
the second if $j<d$. Trim it at the first hit of the second cut and
the preceding last hit of the first, keeping the original endpoint
whenever its cut is absent. This proves the inequality. For $i>0$ the
two variables $L_i,D_{ij}$ can share information from block $i$.

For $x$ in the support of $\law_j$ put
\[
 h_j(x)=\E(e^{zL_j}\mid X_j=x),\qquad m_j=\int h_j\,d\law_j .
\]
In particular $h_0=m_0=1$. Let $Q_{ij}=\bigcap_{i<k<j}G_k^c$ and
$\pi_{ij}=\Pp(Q_{ij})$. For $j\ge1$, separate according to the last
success $i<j$. Given $X_i$, the past defining $L_i$ and the remaining
blocks are independent. In particular, on $G_i\cap Q_{ij}\cap G_j$,
\[
 \E(e^{zL_j}\mid X_i,\ldots,X_j)
       =h_i(X_i)e^{zD_{ij}}.
\]
Write $e^{zD_{ij}}=1+(e^{zD_{ij}}-1)$. Averaging over the last success
and the intervening blocks yields
\begin{align}
 h_j(x)&=a_j+R_j(x),\qquad a_j=\sum_{i<j}p_i\pi_{ij}m_i,\label{eq:rec}\\
 R_j(x)&=\sum_{i<j}\E\left[
  \ind_{G_i\cap Q_{ij}} h_i(X_i)(e^{zD_{ij}}-1)\mid X_j=x\right].\notag
\end{align}
Only successful values of $X_i$ occur in the summand. The weights
$p_i\pi_{ij}$ sum to one because of the initial certain success.
Define $a_0=1$.
Then $a_1=1$ and for $1\le j\le d$ we have
\begin{equation}\label{eq:ratio}
 a_{j+1}=p_jm_j+(1-p_j)a_j=a_j+p_j\int R_j\,d\law_j .
\end{equation}
In particular $a_{d+1}=m_d=\E e^{zT_n}$.

\newpage
\noindent
Write $\|h_i\|_{(i)}$ for its $L^2(\law_i)$ norm. For $|z|$ small,
\begin{equation}\label{eq:Rsum}
                \|R_j\|_{(j)}
        \le C |z|\sum_{i<j} e^{-c(j-i)}\|h_i\|_{(i)} .
\end{equation}
To verify this, use Cauchy--Schwarz at fixed $X_j=x$, with the factor
$\ind_{G_i}|h_i(X_i)|$ in the first norm. Its norm is at most
$\|h_i\|_{(i)}$ by independence. In the second norm use
$|e^{zD_{ij}}-1|\le |z|F e^{|z|F}$ where $F=F_{\max(1,i),j}$.
After integration against $\law_j$, Cauchy--Schwarz again bounds the
contribution by
\[
 |z|\,\|h_i\|_{(i)}\,p_j^{-1/2}\,\pi_{ij}^{1/4}
       \big(\E[F^4 e^{4|z|F}]\big)^{1/4}.
\]
The factor $p_j^{-1/2}$ comes from removing the conditioning on $G_j$.
With $k=j-i$, the tails \eqref{eq:htail}--\eqref{eq:ctail} bound
the last factor by $C(k+1)e^{C|z|(k+1)}$. Indeed, split at
$F=C_0(k+1)$ and integrate the exponential tail above this value.
Since $\pi_{ij}\le(1-p)^{k-1}$, decreasing the disk proves \eqref{eq:Rsum}.

Choose $M>2C\sum_{k\ge1}e^{-ck/2}$ and take $r_0$ small enough that
$Mr_0\le1/2$ and $(1-Mr_0)^{-1}\le e^{c/2}$. Inductively we have
\[
 a_j\ne0,\qquad \|h_j\|_{(j)}\le2|a_j|,\qquad
             |a_{j+1}/a_j-1|\le M|z|.
\]
The claims start at $j=0$. The preceding ratios give
$|a_i/a_j|\le e^{c(j-i)/2}$ for $i<j$, hence
$\|R_j\|_{(j)}\le M|z|\,|a_j|$ by \eqref{eq:Rsum}.
Equations \eqref{eq:rec} and \eqref{eq:ratio} give the two new bounds
and $a_{j+1}\ne0$. Each ratio has an analytic logarithm of size at most
$2M|z|$. Summing these logarithms proves the lemma.
\end{proof}

\lead{Second proof of the normal rate}
Use only this lemma and $\Var(T_n)\asymp d$. For $T=\epsilon\sqrt d$
with $\epsilon$ small, Cauchy's estimates give, for $|t|\le T$,
\[
 \log\E e^{itW_n}=-t^2/2+R(t),\qquad
 |R(t)|\le C|t|^3/\sqrt d\le t^2/4 .
\]
Thus $|\E e^{itW_n}-e^{-t^2/2}|\le C|t|^3e^{-t^2/4}/\sqrt d$.
For clarity, put $D(x)=\Pp(W_n\le x)-\Phi(x)$ and let
$q(x)=(1-\cos x)/(\pi x^2)$, a density with Fourier transform
$(1-|t|)_+$. Write $q_T(x)=Tq(Tx)$. Since $D$ is integrable, Fourier
inversion and integration by parts give
\[
 \|D*q_T\|_\infty\le\frac1{2\pi}
 \int_{-T}^T\frac{|\E e^{itW_n}-e^{-t^2/2}|}{|t|}\,dt\le C/\sqrt d.
\]
Choose $b_0$ with $\int_{|y|>b_0}q(y)\,dy=\delta<1/4$. For $0\le h\le
2b_0/T$, monotonicity of the distribution function and boundedness of
$\phi$ give $\pm D(x\pm h)\ge\pm D(x)-C/T$. Integrating over
$|y|\le b_0/T$ in the convolution, then bounding its tail, gives
\[
 \pm(D*q_T)(x\pm b_0/T)\ge
 (1-\delta)(\pm D(x)-C/T)-\delta\|D\|_\infty .
\]
Taking both suprema gives
$(1-2\delta)\|D\|_\infty\le\|D*q_T\|_\infty+C/T$.
This proves the upper bound in \eqref{eq:be}. The jump argument
\eqref{eq:jump} and the change of normalization in
Section~\ref{sec:normalproof} finish the second proof of Theorem~\ref{th:be}.

\subsection{Identifying the cumulants}
\begin{prop}\label{prop:pressure}
Locally uniformly on a complex neighborhood of zero,
\begin{equation}\label{eq:pressure}
 \frac{H_n(z)}{\log n}\longrightarrow
 \Lambda(z)=\frac1{24}-\frac{3}{2\pi^2}
                  \arccos^2\!\left(\frac{\sqrt3}{2}e^z\right),
\end{equation}
where $\arccos(\sqrt3/2)=\pi/6$. In particular
$H_n'''(0)/\log n\to\lambda$.
\end{prop}
\newpage
\begin{proof}
Fix a real $w<0$ close to zero, so $e^{wT}\le1$ for nonnegative costs. Write $T^+(r,R)$ for
the crossing time of the half-annulus in \cite[Section~2]{JY}. The path
stays in $D_R\setminus D_r$ and pays for its inside sites. Its endpoints
neighbor the inner and outer external arcs, which exclude the two external
chains below the real line. We keep this convention here and use buffers
when passing between distinct boundaries.

By \cite[Proposition~6]{JY}, for fixed $1\le r<R$ and $t=\log(R/r)$,
\[
 \lim_{\tau\to\infty}\E e^{wT^+(\tau r,\tau R)}
     =g_t(w):=\E e^{wN(e^{-t})}.
\]
The exterior color in that proposition does not enter $T^+$.
Here $N(e^{-t})$ is the last index for which the reflected domain contains
the closed disk of radius $e^{-t}$ about zero, starting with the unit disk. By \cite[Theorem~2]{JY}, the negative log conformal radii
$P_k$ are partial sums of independent copies of a positive variable $Z_1$
with
\begin{equation}\label{eq:mgf}
 M(s)=\E e^{sZ_1}=
 \frac{\sqrt3}{2\cos\!\left(\pi\sqrt{1/36+2s/3}\right)},\qquad s<1/3 .
\end{equation}
Here we use the reflected domains of \cite[Section~3]{JY}. A chordal
exploration from $-1$ to $0$ in the unit half-disk cuts off the right
and left endpoints of the remaining real interval alternately. At each
step, reflect the surviving domain across this interval.
By Koebe's quarter theorem and Schwarz's lemma, the inradius lies
between $e^{-P_k}/4$ and $e^{-P_k}$.
Thus, for $K_t=\min\{k:P_k\ge t\}$ and $t>\log 4$,
\[
 K_{t-\log4}-1\le N(e^{-t})\le K_{t+1}-1 .
\]
The slack in the upper bound avoids any convention at equality.

Choose the small positive solution $s$ to $e^wM(s)=1$. Tilt each
increment by $d\Pp_*/d\Pp=e^{w+sZ_1}$. Summing over $K_t=k$ gives
\[
 \E e^{wK_t}=\sum_{k\ge1}\E_*[e^{-sP_k}\ind_{\{K_t=k\}}]
             =\E_* e^{-sP_{K_t}} .
\]
The tilted steps have positive finite mean. The strong law gives
$P_{K_t}/t\to1$ almost surely, by sandwiching $t$ between successive
partial sums. The expectation is at most $e^{-st}$ and at least
$e^{-s(1+\epsilon)t}\Pp_*(P_{K_t}\le(1+\epsilon)t)$ for any $\epsilon>0$.
Letting $\epsilon\downarrow0$ and using the two bounds on $N$ proves
\begin{equation}\label{eq:renew}
           \lim_{t\to\infty}t^{-1}\log g_t(w)=-s=\Lambda(w).
\end{equation}
The final equality follows by inverting \eqref{eq:mgf} near $s=0$.

\lead{Transfer to the discrete radial cost}
Take an integer $L\ge3$, $A=b^L$ and $J=\lfloor\log_A n\rfloor$.
Take $n$ large enough that $J\ge3$.
Every admissible radial path contains, in disjoint sets of sites,
crossings for $T^+(A^j,A^{j+1})$, $1\le j\le J-2$. Take the segment after
the last exit from $D_{A^j}$ before the first exit from $D_{A^{j+1}}$.
The two neighboring sites are on or above the real line. The inner
one meets the open half-disk by Section~\ref{sec:geo}.
Independence and $w<0$ give
\begin{equation}\label{eq:upfixed}
 \E e^{wT_n}\le\prod_{j=1}^{J-2}\E e^{wT^+(A^j,A^{j+1})}.
\end{equation}

For the reverse bound, for each $1\le j\le J$ require a blue half-circuit
between $A^j/2$ and $2A^j$. Each event has probability at least $p_*>0$
independent of $L,j$. On their intersection,
\begin{equation}\label{eq:seams}
 T_n\le T_{A^2}+\sum_{j=1}^J T^+(A^j/b,bA^{j+1}) .
\end{equation}

\newpage
\noindent
Indeed the first path meets the first cut. The crossing indexed by $j$
starts near $A^j/b$ and ends near $bA^{j+1}$. It must meet the cut at
scale $A^j$ and, if $j<J$, the one at $A^{j+1}$ as well. Join the paths for free along
these cuts and truncate at the first exit from $D_n$. The final crossing
ends beyond $D_n$ since $n<A^{J+1}$. The construction may use the infinite
coloring beyond the target. All cut indicators and all factors $e^{wT}$
are nonincreasing in the site costs. Positive association for the product
measure therefore gives
\[
 \E e^{wT_n}\ge
     p_*^J\,\E e^{wT_{A^2}}\prod_{j=1}^J\E e^{wT^+(A^j/b,bA^{j+1})}.
\]
For fixed $L$, $J/\log n\to1/(L\log b)$, and the first radial term
contributes a constant to the logarithm. By the fixed-ratio limit, the
logarithms of the individual annular factors converge to the logarithm
of a strictly positive number. Take Ces\`aro means of these logarithms. Together with
\eqref{eq:upfixed} this gives
\begin{align*}
 \frac{\log p_*+\log g_{(L+2)\log b}(w)}{L\log b}
 &\le\liminf_{n\to\infty}\frac{H_n(w)}{\log n}\\
 &\le\limsup_{n\to\infty}\frac{H_n(w)}{\log n}
 \le\frac{\log g_{L\log b}(w)}{L\log b}.
\end{align*}
Let $L\to\infty$ in \eqref{eq:renew}. This proves convergence on the
negative real interval without interchanging the two limits.

\lead{Differentiation}
By Lemma~\ref{lem:analytic} the family $H_n(z)/\log n$ is locally bounded
in a common disk around zero. Every subsequence has a locally uniformly
convergent subsequence by Montel's theorem. Its limit agrees with
$\Lambda$ on the negative interval, hence throughout a smaller disk by
the identity theorem. Cauchy's formula now gives convergence of all
derivatives there. With $\xi(z)=\arccos((\sqrt3/2)e^z)$,
\[
 \xi'=-\cot\xi,\qquad
 \xi(0)=\pi/6,\quad
 \xi'(0)=-\sqrt3,\quad \xi''(0)=-4\sqrt3,\quad
 \xi'''(0)=-40\sqrt3 .
\]
Substitution into \eqref{eq:pressure} yields
\[
 \Lambda'(0)=\kappa,\qquad \Lambda''(0)=\nu,\qquad
 \Lambda'''(0)=\frac{20\sqrt3}{\pi}-\frac{108}{\pi^2}=\lambda .
 \qedhere
\]
\end{proof}

\subsection{Frequencies away from zero}
The estimate below ensures that the lattice has no additional periodicity
visible at leading order. The proof uses only the product measure and
crossings at bounded ratios.
\begin{lemma}\label{lem:freq}
There are $C,c>0$ such that for all $t\in\R$,
\begin{equation}\label{eq:freq}
       \big|\E e^{itT_n}\big|\le C\exp\{-cd\sin^2(t/2)\}.
\end{equation}
\end{lemma}
\begin{proof}
Use the disjoint triples $(i,i+1,i+2)$ of full blocks with $i=2,5,8,\ldots$
and $i+2<d$. Expose everything except their middle blocks. A triple is
active if both outer blocks are successful. Reveal also the middle blocks
of inactive triples.

\newpage
\noindent
Given the exposed data, the remaining middle blocks have their original
independent laws, as activity depends only on the flanks. Split at both
selected blue cuts of every active triple. The radial cost is now
\[
 T_n=C_{\rm ext}+\sum_{i:\,\text{triple }i\text{ active}} D_{i,i+2}.
\]
All passages in $C_{\rm ext}$ avoid the unexposed blocks and are known.
Each remaining cost $D=D_{i,i+2}$ is a function of a single unexposed
block and its two flanks. Thus the summands are conditionally independent.

\fig{triples}{triples}{An active triple. Once the two blue cuts have been
selected, only the middle block is random. A red half-circuit there
forces a positive cost. A blue crossing through the triple guarantees
zero cost between the cuts.}

Write $p_k=\Pp(D=k\mid\text{exposed data})$ on activity and $p_k=0$
otherwise. In an active triple a red half-circuit in the middle block
forces $D\ge1$, so $1-p_0\ge c$ by RSW. We also have
\begin{equation}\label{eq:bk}
             p_1\ge p_0(1-p_0).
\end{equation}
In fact, $D\ge2$ implies disjoint occurrence of $\{D\ge1\}$ with itself
in the remaining product measure. Use the red cells at passage levels
one and two from the inner cut, as in Section~\ref{sec:code}. Every
path to the outer cut meets both sets. For each set, fixing its red cells
in the middle block suffices to force $D\ge1$ because the rest of the
set is already fixed. These are disjoint sets of witnesses.
The van den Berg--Kesten inequality gives
$\Pp(D\ge2\mid\text{exposed data})\le(1-p_0)^2$, proving \eqref{eq:bk}.

The event of activity together with a blue radial crossing through the
entire triple has probability bounded below by RSW and positive
association. Such a crossing joins the two cuts, so $\E p_0\ge c$.
It follows that
\[
 \E[p_0p_1]\ge c\,\E[p_0^2]\ge c'>0.
\]
On activity, square the conditional characteristic function using an
independent copy. Keeping the two pairs $(0,1),(1,0)$ in the deficit
from one gives
\[
 \left|\sum_k p_k e^{itk}\right|^2
     \le 1-4p_0p_1\sin^2(t/2).
\]
Its square root is at most $1-2p_0p_1\sin^2(t/2)$, a bound equal to one
on inactivity. Multiply the bounds, then average. The products $p_0p_1$
are independent over triples since their exposed flanks are disjoint.
There are $d/3+O(1)$ triples, which proves \eqref{eq:freq}.
\end{proof}

\newpage
\subsection{A rounded normal approximation}
Write $\sigma=\sigma_n$, $\gamma_3=H_n'''(0)$ and
$\varphi_n(t)=\E e^{itT_n}$. Then $\Var(T_n)\asymp d$ and $|\gamma_3|\le Cd$.
Lemma~\ref{lem:analytic} and Cauchy's estimates for the Taylor coefficients
give, on a fixed interval $|t|\le t_0$,
\[
 H_n(it)=it\,\E T_n-\tfrac12\sigma^2t^2+\gamma_3(it)^3/6+O(d|t|^4).
\]
Put $\widehat g(t)=e^{it\,\E T_n-\sigma^2t^2/2}(1+\gamma_3(it)^3/6)$. By decreasing
$t_0$ so that the fourth-order remainder is at most $\sigma^2 t^2/4$,
\begin{equation}\label{eq:smallfreq}
 |\varphi_n(t)-\widehat g(t)|\le C(d|t|^4+d^2|t|^6)e^{-cdt^2}
 \qquad(|t|\le t_0).
\end{equation}
Here the cubic term is purely imaginary and $|e^{iu}-1-iu|\le u^2/2$
for real $u$. For $t_0\le|t|\le\pi$ both functions are $O(e^{-cd})$
by \eqref{eq:freq} and the Gaussian factor.

Let $H_3(x)=x^3-3x$. Define a signed density of mass one and its
rounded weights by
\[
 g(y)=\frac{\phi(x)}{\sigma}\left(1+\frac{\gamma_3}{6\sigma^3}H_3(x)\right),
 \quad x=\frac{y-\E T_n}{\sigma},\qquad
 g_k=\int_{k-1/2}^{k+1/2}g(y)\,dy .
\]
Since $H_3\phi=-\phi'''$, the Fourier transform of $g$ with phase $e^{ity}$
is $\widehat g$. Apply Poisson summation to the convolution of $g$ with
$\ind_{[-1/2,1/2]}$. With $\operatorname{sinc} u=\sin(u)/u$ and value
one at zero, this gives
\begin{equation}\label{eq:poisson}
 G(t)=\sum_{k\in\Z}g_k e^{ikt}
   =\sum_{\ell\in\Z}\widehat g(t+2\pi\ell)
                        \operatorname{sinc}((t+2\pi\ell)/2).
\end{equation}
The convolution is rapidly decreasing and smooth, so the identity holds
pointwise. On $[-\pi,\pi]$ the term $\ell=0$ differs from $\widehat g(t)$
by at most $Ct^2 e^{-cdt^2}$. The remaining sum is $O(|t|e^{-cd})$,
since $|t+2\pi\ell|\ge\pi|\ell|$ for $\ell\ne0$ and
$|\sin(t/2+\pi\ell)|\le |t|/2$. The factor $|t|$ is needed at zero.

\lead{Inversion with a uniform error}
For a finite interval of integers $[-M,k]$, the geometric sum of phases
has modulus at most $C/|t|$ for $0<|t|\le\pi$. Apply Fourier inversion
to the difference of the weights on that interval, then let $M\to\infty$.
Equations \eqref{eq:smallfreq}--\eqref{eq:poisson} give
\begin{equation}\label{eq:inv}
 \sup_{k\in\Z}\left|\Pp(T_n\le k)-\sum_{j\le k}g_j\right|
 \le C\int_{-\pi}^{\pi}\frac{|\varphi_n(t)-G(t)|}{|t|}\,dt
 \le C'd^{-1}.
\end{equation}
Indeed the integrals with numerators
$(t^2+d|t|^4+d^2|t|^6)e^{-cdt^2}$ are $O(d^{-1})$ by
$u=\sqrt d\,t$. The remaining errors are exponentially small.

\lead{Local expansion and largest jump}
Inversion at one integer requires no factor $1/|t|$. The same estimates
give $\sup_k|\Pp(T_n=k)-g_k|=O(d^{-3/2})$. On the other hand
$\|g''\|_\infty=O(\sigma^{-3})$, since each Gaussian derivative is
bounded and $\gamma_3=O(\sigma^2)$. Integrating symmetrically gives
$g_k=g(k)+O(\sigma^{-3})$. Thus, for $x_k=(k-\E T_n)/\sigma$,
\begin{equation}\label{eq:locedge}
 \Pp(T_n=k)=
 \frac{\phi(x_k)}{\sigma}
 \left[1+\frac{\vartheta_n}{\sigma}H_3(x_k)\right]
       +O(\sigma^{-3})\qquad(k\in\Z).
\end{equation}
The error is uniform. Since $H_3\phi$ is bounded, the largest atom is
at most $\phi(0)/\sigma+O(\sigma^{-2})$. An integer nearest to $\E T_n$
gives the matching lower bound. Half this jump, scaled by $\sqrt{\log n}$,
tends to $1/\sqrt{8\pi\nu}$, a lower bound for approximation by any
continuous law under any positive affine normalization, by the argument
of \eqref{eq:jump}. The shift $a=\vartheta$ attains it to first order.

\newpage
\noindent
For $k=\lfloor\E T_n+\sigma x\rfloor$, the last interval ends at $k+1/2$.
Its standardized endpoint is
\[
 y=\frac{k+1/2-\E T_n}{\sigma}
   =x+\frac{1/2-\langle\E T_n+\sigma x\rangle}{\sigma}.
\]
Integrating the density and using $((1-y^2)\phi(y))'=H_3(y)\phi(y)$ gives
\[
 \sum_{j\le k}g_j=\Phi(y)+
            \frac{\gamma_3}{6\sigma^3}(1-y^2)\phi(y).
\]
Taylor expansion at $x$ has a uniform $O(\sigma^{-2})$ error after keeping
the linear term of $\Phi$ and the constant term of the correction.
Indeed $|y-x|\le1/(2\sigma)$, and $\Phi''$ and $H_3\phi$ are bounded.
At a jump, $\E T_n+\sigma x$ is an integer, so $y=x+1/(2\sigma)$.
This proves \eqref{eq:edge} for every real $x$.

\subsection{Taking the supremum}
For a bounded real shift $a$, apply \eqref{eq:edge} at $x-a/\sigma$.
Expand only the smooth factors, keeping the jump locations fixed. Then
\begin{align}
 &\Pp(W_n+a/\sigma\le x)-\Phi(x)\notag\\
 &\qquad=\frac{\phi(x)}{\sigma}
    \left[\frac12-\langle\E T_n+\sigma x-a\rangle+\vartheta_n(1-x^2)-a\right]
         +O(\sigma^{-2}).\label{eq:shift}
\end{align}
By Proposition~\ref{prop:pressure}, $\vartheta_n\to\vartheta$ with
$0<\vartheta<1/4$. Put $m_n=1/2+|\vartheta_n-a|$. For large $n$,
\[
 e^{-x^2/2}(m_n+|\vartheta_n|x^2)
       \le m_n e^{-x^2/2}(1+x^2/2)\le m_n ,
\]
since $|\vartheta_n|\le1/4\le m_n/2$. This bounds the absolute leading
term in \eqref{eq:shift} by $\phi(0)m_n/\sigma$.

For the lower bound, choose $k\in\Z$ nearest to $\E T_n-a$. At
$x_0=(k-\E T_n+a)/\sigma$ we have $|x_0|\le1/(2\sigma)$. Since
$\langle k\rangle=0$, the lattice term is $1/2$ at $x_0$ and has left
limit $-1/2$. Use the value at $x_0$ if $\vartheta_n\ge a$ and the
left limit otherwise.
The smooth factors differ from their values at zero by $O(\sigma^{-2})$.
Consequently
\begin{equation}\label{eq:finiteK}
 \DK(W_n+a/\sigma,Z)=
 \frac{1/2+|\vartheta_n-a|}{\sqrt{2\pi}\,\sigma}+O(\sigma^{-2})
\end{equation}
uniformly for bounded $a$. Figure~\ref{fig:saw} illustrates the two
one-sided values and the minimizing shift.

\lead{Limit and rate of the coefficient}
By \eqref{eq:JY} and Proposition~\ref{prop:pressure} alone,
$\Var(T_n)/\log n\to\nu$ and $\vartheta_n\to\vartheta$. Therefore
\[
 \sqrt{\log n}\,\DK(W_n+a/\sigma,Z)\ \longrightarrow\ K(a).
\]
For the quantitative statement use \eqref{eq:var} and \eqref{eq:third}.
They give
\[
 \vartheta_n=\frac{\lambda\log n+O(1)}{6(\nu\log n+O(1))}
   =\vartheta+O((\log n)^{-1}),\qquad
 \frac{\sigma}{\sqrt{\nu\log n}}=1+O((\log n)^{-1}).
\]
Since $|\,|x|-|y|\,|\le |x-y|$, substituting these estimates into
\eqref{eq:finiteK} proves \eqref{eq:K}, including at $a=\vartheta$.

For the normalization in \eqref{eq:explicit} write $Y_n=r(W_n+a/\sigma)$, where
\[
 a=\E T_n-\kappa\log n=C_E+O(n^{-\rho}),\qquad
 r=\frac{\sigma}{\sqrt{\nu\log n}}=1+O((\log n)^{-1}).
\]
A change of variables in the supremum bounds the effect of scaling by
$\sup_x|\Phi(rx)-\Phi(x)|=O((\log n)^{-1})$. The estimate \eqref{eq:finiteK}
is uniform for bounded shifts, and $K$ is Lipschitz. Hence the leading
coefficient for $Y_n$ is $K(C_E)$, with the stated error. This proves
Theorem~\ref{th:edge}. \hfill$\square$

\newpage
\subsection{Consequences for moments and quantiles}

Write $t=\log n$. The correction to the centering in \cite[Remark~2]{JY}
can be taken to be zero, since $(\E T_n-\kappa t)/\sqrt{\nu t}\to0$.
Its effect on the leading error is measured by $K(C_E)$ in Theorem~\ref{th:edge}.

For $0<u<1$ let $z_u=\Phi^{-1}(u)$ and use the left quantile
$Q_n(u)=\inf\{y:\Pp(T_n\le y)\ge u\}$. For every fixed $p>0$,
\begin{equation}\label{eq:consequences}
 \E|W_n|^p\longrightarrow\E|Z|^p,\qquad
 Q_n(u)=\E T_n+\sigma_n z_u+O_u(1).
\end{equation}
Indeed, Lemma~\ref{lem:analytic} gives
$H_n(z)-z\,\E T_n=O(d|z|^2)$ on a smaller disk by Cauchy's estimates.
For any fixed small $b_0>0$, substitution of $z=\pm b_0/\sigma_n$ and
$\Var(T_n)\asymp d$ give
\[
  \sup_{n\ge 8}\E e^{b_0|W_n|}
  \le\sup_{n\ge 8}\big(\E e^{b_0W_n}+\E e^{-b_0W_n}\big)<\infty.
\]
This gives uniform integrability for every fixed power, proving moment
convergence. For the quantile assertion, take $\delta_n=C/\sqrt{\log n}$ as in
\eqref{eq:be}. Then $(Q_n(u)-\E T_n)/\sigma_n$ lies between $\Phi^{-1}(u-2\delta_n)$ and
$\Phi^{-1}(u+2\delta_n)$ for large $n$. Both endpoints differ from
$z_u$ by $O_u(\delta_n)$. Since $\sigma_n\delta_n=O(1)$, the claim follows
without assuming that the distribution has a density.

Using \eqref{eq:mean}--\eqref{eq:var} to change the normalization gives
\begin{equation}\label{eq:expq}
 \frac{\E|T_n-\kappa t|^p}{(\nu t)^{p/2}}\longrightarrow\E|Z|^p,
 \qquad Q_n(u)=\kappa t+\sqrt{\nu t}\,z_u+O_u(1).
\end{equation}
Thus $T_n/t-\kappa$ is $O_{\Pp}(t^{-1/2})$ and cannot be
$o_{\Pp}(t^{-1/2})$, since the rescaled limit is nondegenerate.
The bias--variance identity yields
\begin{align}
 \Var(T_n/t)&=\frac{\nu}t+\frac{C_V}{t^2}
                         +O(n^{-\rho}/t^2),\label{eq:vscale}\\
 \E[(T_n/t-\kappa)^2]&=\frac{\nu}t+\frac{C_V+C_E^2}{t^2}
                         +O(n^{-\rho}/t^2).\label{eq:mse}
\end{align}
The squared bias in \eqref{eq:mse} comes from the same constant $C_E$
that enters $K(C_E)$ in Theorem~\ref{th:edge}.

\subsection{Centering by the mean in the full plane}\label{sec:bulk}
For $T_n^{\mathrm{full}}$ from Remark~\ref{rem:full}, let
$\sigma_n^\circ=\sqrt{\Var(T_n^{\mathrm{full}})}$ and put
$\vartheta_n^\circ=\E[(T_n^{\mathrm{full}}-\E T_n^{\mathrm{full}})^3]/(6\Var(T_n^{\mathrm{full}}))$.
With circuits in place of half-circuits the splitting, resampling and
Fourier arguments give \eqref{eq:be}, \eqref{eq:edge}, \eqref{eq:locedge}
and \eqref{eq:finiteK} for $W_n^\circ$ from Remark~\ref{rem:fullclt}.
Indeed, an enclosing blue circuit separates the two circles, and RSW
gives the same uniform bounds on the probabilities of the cuts and crossings.

In Proposition~\ref{prop:pressure} use Yao's annular limit
\cite[Proposition~3.1]{Ylimit}. To keep the annuli in \eqref{eq:upfixed}
disjoint even at their endpoints, use radii $bA^j,A^{j+1}/b$ there.
The upper bound then uses $g_{(L-2)\log b}(w)$ in place of $g_{L\log b}(w)$,
with the same limit after division of its logarithm by $L\log b$.
The $\mathrm{CLE}_6$ transform \cite{SSW} and the renewal calculation give, near zero,
\[
 M_\circ(s)=\frac{1}{2\cos(\pi\sqrt{1/9+4s/3})},\qquad
 \Lambda_\circ(z)=\frac{1}{12}-\frac{3}{4\pi^2}\arccos^2(e^z/2).
\]
Thus $\Var(T_n^{\mathrm{full}})/\log n\to \nu_\circ=\Lambda_\circ''(0)>0$ and
$\vartheta_n^\circ\to\vartheta_\circ=\Lambda_\circ'''(0)/(6\nu_\circ)\in(0,1/4)$.
By \eqref{eq:finiteK},
\[
 \DK(W_n^\circ,Z)=\frac{1/2+|\vartheta_n^\circ|}{\sqrt{2\pi}\,\sigma_n^\circ}
       +O((\log n)^{-1})
 \ \sim\ \frac{1/2+|\vartheta_\circ|}{\sqrt{2\pi \nu_\circ\log n}} .
\]
The $O((\log n)^{-1})$ error uses the actual cumulants. To retain it with a
constant coefficient one needs quantitative control of their convergence.

\newpage
\appendix
\section{A uniform estimate at a tangent line}\label{sec:arm}
The line at a point of the stopping semicircle can have any direction.
We record the uniformity required in Section~\ref{sec:couple}. An arm
across a band of radii $r,R$ about $x$ means a monochromatic site path
from the inner circle to the outer one, with endpoints understood up to
a fixed multiple of the mesh. All colors in the estimate are independent
fair colors. Boundary wiring is excluded.

\begin{lemma}\label{lem:arm}
There are $C,\zeta>0$ such that for $\eta\le r<R$ the probability of
three vertex-disjoint arms, using both colors, lying in a prescribed
half-plane through $x$ enlarged by $O(\eta)$ is at most
\[
                          C(r/R)^{1+\zeta}.
\]
The constants are uniform in the center, the orientation and the mesh
$\eta$, for a fixed bound on the mesh errors.
\end{lemma}
\begin{proof}
For a horizontal half-plane the probability of two arms, one of each
color, is at most $C r/R$. This follows from
\cite[Theorem~23, item~1, and Section~4.6]{Nol}. More explicitly, the
probability from the mesh to scale $s$ is comparable to $\eta/s$
for $s$ larger than a fixed multiple of $\eta$.
Quasi-multiplicativity bounds the two-scale probability by a constant
times the ratio of the probabilities to $R$ and to $r$. Changes by fixed
factors in the radii, including switching between boxes and circles,
only change the constant.

\lead{A fixed ratio in an arbitrary direction}
Fix $M>32$. We claim an upper bound $C_0/M$ for two opposite-color
arms across $r,Mr$, provided $\eta/r$ is small enough depending on $M$.
Here $C_0$ is independent of $M$. Rescale by $r$ and translate a nearest
lattice site to the origin. For the inward unit normal $v$ choose a unit
vector $w$ from a fixed finite net with $|w-v|\le1/(10M)$. Inside radius
$M+1$ the allowed half-plane, including the mesh errors, has a fixed
margin in $\{y:(y+2w)\cdot w>0\}$. The two arms therefore cross radially
the same fixed quadrilateral
\[
        4<|y+2w|<M/2,\qquad (y+2w)\cdot w>0 .
\]
The margins allow the usual hexagon discretization of the quadrilateral.

The event of both radial colors is a blue radial crossing together with
the absence of a blue transverse crossing, by the Hex alternative.
For this pair of quadrilaterals with interchanged sides, the joint crossing
law converges to a rotation-invariant limit by \cite[Section~2.3]{GPS}.
Thus its limiting probability is at most $C/M$ by the horizontal bound.
For that bound first move the center on the horizontal boundary to a
nearby lattice site a few rows farther out. The radial crossings then
contain arms between radii $5$ and $M/3$ in a lattice half-plane. Finiteness of
the net gives a common mesh threshold. There is no union factor, since
the chosen $w$ depends only on the prescribed line.

\lead{The third arm}
The probability of a full-plane arm of either color across the band is
at most $C M^{-\xi}$ for some $\xi>0$ by RSW. The pair and the remaining
arm have disjoint witnesses. The BK--Reimer inequality
\cite[Lemma~2.3]{DGLZ} bounds the probability of all three by
$C_1 M^{-1-\xi}$. Fix $\zeta\in(0,\xi)$, then choose $M$ large enough
to make this at most $(2M)^{-1-\zeta}$. Test bands of ratio $M$ with
successive inner radii in ratio $2M$. After skipping a bounded number
of initial bands to meet the mesh threshold, the tested bands are
independent. There are at least $\log(R/r)/\log(2M)-O(1)$ of them.
Multiplication proves the lemma.
\end{proof}

\newpage
\section{Annular estimates from crossing probabilities}\label{sec:elem}
Here we derive the inputs to Theorem~\ref{th:be} from RSW, positive
association and BK \cite[Section~2]{DGLZ}, independently of \eqref{eq:JY}.

\lead{An exponential tail on a fixed shape}
Let $M$ be the minimum cost of a path between two deterministic sets of
vertices in a finite graph. If a free crossing has probability at least
$p$, then
\begin{equation}\label{eq:bkcost}
                  \Pp(M\ge k)\le (1-p)^k,\qquad k\ge1.
\end{equation}
Label each vertex by its least cost from the starting set. The first
label is at most one. Along an edge it can increase only by one, at a
red vertex. On $M\ge k$, every path therefore meets the red vertices of
label $j$ for each $1\le j\le k$. These sets certify $k$ disjoint
occurrences of $\{M\ge1\}$, so BK applies. With some colors fixed one
needs only the random red vertices in each witness.

\lead{Crossing a long band}
Suppose first that $r\ge64$ and put $s_j=8^jr$, $0\le j\le J$, with
$J$ minimal such that $s_J\ge4R$. For $0\le j<J$ take a path of minimum
cost $M_j=H(s_j/4,4s_{j+1})$. For $1\le j<J$ let $N_j$ be the least
cost of a left-to-right bottom-side crossing in $A(s_j,2s_j)$.
Each such crossing separates the two radial boundaries and meets the
paths for both $M_{j-1}$ and $M_j$. Joining at these crossings gives
a route from inside $D_r$ to beyond $D_R$. Trim it at its first exit
from $D_R$ and its preceding last exit from $D_r$. Consequently,
\[
               H(r,R)\le\sum_{0\le j<J} (M_j+N_j),\qquad N_0=0 .
\]
For $M_j$, trim a vertical blue crossing of a rectangle centered on the
imaginary axis, of width $s_j/8$, extending from height $s_j/8$ to
$5s_{j+1}$. It starts inside the inner disk and ends beyond the outer one.
For $N_j$, join crossings in a fixed chain of rectangles along the semicircle
of radius $3s_j/2$, reaching the bottom row at both ends. A transverse
crossing in each overlap joins consecutive pieces. All aspect ratios are
bounded. RSW and positive association therefore give a uniform positive
probability of zero cost in either case.

It follows from \eqref{eq:bkcost} that all individual costs have a uniform
exponential moment. By Cauchy--Schwarz this also holds for $M_j+N_j$.
Within each class of $j$ modulo three these sums use disjoint sites,
since $s_{j+3}/4=128s_j>4s_{j+1}$. Independence within each class and
H\"older over the three classes give
$\E\exp(\delta H(r,R))\le C^J$ for some $\delta>0$. Markov's inequality
and $J\le C(1+\log(R/r))$ give \eqref{eq:htail}. For small $r$, start
at $s_0=64$ and connect the first path to $0$ in a fixed disk, paying
a bounded extra cost. This also proves \eqref{eq:ctail}, after handling
bounded $R$ by increasing the constants.

\lead{Variance of the radial cost}
Resampling block $i$ changes $T_n$ by $A_i$ in
Section~\ref{sec:stein}. The identity $\E V=1$ after \eqref{eq:stein}, Cauchy--Schwarz, $\E B_i^2=\E A_i^2$ and Lemma~\ref{lem:local}
give $\Var(T_n)\le\tfrac12\sum_i\E A_i^2\le Cd$. For the lower bound group the full blocks in
disjoint triples as in Figure~\ref{fig:triples}. Reveal all blocks except the
middles of triples with two successful flanks. Splitting at the blue cuts
makes the remaining costs conditionally independent. Each active cost $D$ with
conditional probability $p_0$ of being zero has conditional variance at
least $p_0(1-p_0)$, by taking two independent copies. The middle red
half-circuit gives $1-p_0\ge c$ on activity. With $p_0=0$ on inactivity,
positive association of the two blue cuts and a blue radial crossing
through the triple gives $\E p_0\ge c$ by RSW. Thus the expected
conditional variance is at least $c'd$ for large $d$. Total variance
gives $\Var(T_n)\asymp d\asymp\log n$, as required.

\newpage
\markright{Acknowledgments and AI use}
\phantomsection
\addcontentsline{toc}{section}{Acknowledgments}
\section*{Acknowledgments}
\begingroup
\fontsize{10.2}{12.5}\selectfont
\noindent This work is supported by the National Natural Science Foundation of China
\mbox{(No.~12288201)} and the Key Laboratory of Random Complex Structures and Data Science, CAS \mbox{(No.~2008DP173182)}.\par
\endgroup

\phantomsection
\addcontentsline{toc}{section}{AI Use Statement}
\section*{AI Use Statement}
After the work \cite{DGLZ}, the authors realized that it might be possible
to prove Theorem~\ref{th:sharp} by modifying the argument for sharp
asymptotics of arm probabilities. Building on this approach, the proof
of Theorem~\ref{th:sharp} was obtained using ChatGPT-6.1. The proofs of
Theorems~\ref{th:be} and~\ref{th:edge} were completely generated by
ChatGPT-6.2 and 6.3. A large part of the paper has been verified by the
authors. The authors take full responsibility for the content of the
paper, and will submit a more readable version.

\phantomsection
\addcontentsline{toc}{section}{References}
\markright{References}
\begingroup
\small
\setlength{\parskip}{1pt}

\endgroup


\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{4.4pt}
\bibitem{ADH}
A. Auffinger, M. Damron and J. Hanson.
\emph{50 Years of First-Passage Percolation}.
University Lecture Series \textbf{68}, American Mathematical Society,
Providence, RI, 2017. \doi{10.1090/ulect/068}. See \ax{1511.03262}.

\bibitem{BR}
I. Binder and L. Richards.
Power rate of convergence of discrete curves: framework and applications.
Preprint, version of 3 November 2026. \ax{2407.10243v3}.

\bibitem{CNCLE}
F. Camia and C. M. Newman.
Two-dimensional critical percolation: the full scaling limit.
\emph{Comm. Math. Phys.} \textbf{268} (2006), 1--38.
\doi{10.1007/s00220-006-0086-1}. See \ax{math/0605035}.

\bibitem{CNSLE}
F. Camia and C. M. Newman.
Critical percolation exploration path and $\mathrm{SLE}_6$: a proof of convergence.
\emph{Probab. Theory Related Fields} \textbf{139} (2007), 473--519.
\doi{10.1007/s00440-006-0049-7}. See \ax{math/0604487}.

\bibitem{CCD}
J. T. Chayes, L. Chayes and R. Durrett.
Critical behavior of the two-dimensional first passage time.
\emph{J. Statist. Phys.} \textbf{45} (1986), 933--951.
\doi{10.1007/BF01020583}.

\bibitem{CD}
J. T. Cox and R. Durrett.
Some limit theorems for percolation processes with necessary and sufficient
conditions. \emph{Ann. Probab.} \textbf{9} (1981), 583--603. MR0624685.

\bibitem{DHL}
M. Damron, J. Hanson and W.-K. Lam.
Universality of the time constant for 2D critical first-passage percolation.
\emph{Ann. Appl. Probab.} \textbf{33} (2023), 1701--1731.
\doi{10.1214/22-AAP1808}. See \ax{1904.12009}.

\bibitem{DLW}
M. Damron, W.-K. Lam and X. Wang.
Asymptotics for 2D critical first passage percolation.
\emph{Ann. Probab.} \textbf{45} (2017), 2941--2970.
\doi{10.1214/16-AOP1129}. See \ax{1505.07544}.

\bibitem{DGLZ}
H. Du, Y. Gao, X. Li and Z. Zhuang.
Sharp asymptotics for arm probabilities in critical planar percolation.
\emph{Comm. Math. Phys.} \textbf{405} (2024), article 182.
\doi{10.1007/s00220-024-05028-0}.
Numbered results in the text refer to \ax{2205.15901v1}.

\bibitem{KPZ}
\emph{Fluctuations and curvature in planar first-passage percolation}.
Preprint contributed by S. Armstrong, 14 December 2026.
\href{https://hexagonmath.org/2612.02098v1}{Hexagon 2612.02098v1},
\href{https://hexagonmath.org/pdf/2612.02098v1\#page=1}{Theorem~A}.

\bibitem{GPS}
C. Garban, G. Pete and O. Schramm.
Pivotal, cluster, and interface measures for critical planar percolation.
\emph{J. Amer. Math. Soc.} \textbf{26} (2013), 939--1024.
\doi{10.1090/S0894-0347-2013-00772-9}. See \ax{1008.1378}, Section~2.3.

\newpage
\setlength{\itemsep}{6.3pt}
\bibitem{HW}
J. M. Hammersley and D. J. A. Welsh.
First-passage percolation, subadditive processes, stochastic networks, and
generalized renewal theory. In J. Neyman and L. M. Le Cam (eds.),
\emph{Bernoulli 1713, Bayes 1763, Laplace 1813}, 61--110. Springer, Berlin, 1965.
\href{https://doi.org/10.1007/978-3-642-49749-0_7}{\texttt{10.1007/978-3-642-49749-0\_7}}.

\bibitem{JY}
J. Jiang and C.-L. Yao.
Critical first-passage percolation starting on the boundary.
\emph{Stochastic Process. Appl.} \textbf{129} (2019), 2049--2065.
\doi{10.1016/j.spa.2018.06.008}.
Theorem numbers refer to the version \ax{1612.01803v3}.

\bibitem{Kes}
H. Kesten.
Aspects of first passage percolation. In P.-L. Hennequin (ed.),
\emph{\'Ecole d'\'Et\'e de Probabilit\'es de Saint-Flour XIV, 1984},
Lecture Notes in Math. \textbf{1180}, 125--264. Springer, Berlin, 1986.
\doi{10.1007/BFb0074919}.

\bibitem{KZ}
H. Kesten and Y. Zhang.
A central limit theorem for \textquotedblleft critical\textquotedblright\
first-passage percolation in two dimensions.
\emph{Probab. Theory Related Fields} \textbf{107} (1997), 137--160.
\doi{10.1007/s004400050080}.

\bibitem{Nol}
P. Nolin.
Near-critical percolation in two dimensions.
\emph{Electron. J. Probab.} \textbf{13} (2008), 1562--1623.
\doi{10.1214/EJP.v13-565}. See \ax{0711.4948}.

\bibitem{Rich}
L. Richards.
\emph{Convergence rates of random discrete model curves approaching SLE
curves in the scaling limit}.
Ph.D. thesis, University of Toronto, 2021.
\href{https://hdl.handle.net/1807/106368}{\texttt{hdl:1807/106368}}.

\bibitem{Sch}
O. Schramm.
Scaling limits of loop-erased random walks and uniform spanning trees.
\emph{Israel J. Math.} \textbf{118} (2000), 221--288.
\doi{10.1007/BF02803524}. See \ax{math/9904022}.

\bibitem{SSW}
O. Schramm, S. Sheffield and D. B. Wilson.
Conformal radii for conformal loop ensembles.
\emph{Comm. Math. Phys.} \textbf{288} (2009), 43--53.
\doi{10.1007/s00220-009-0731-6}. See \ax{math/0611687}.

\bibitem{SZind}
Q.-M. Shao and Z.-S. Zhang.
Berry--Esseen bounds for functionals of independent random variables.
\emph{Stochastic Process. Appl.} \textbf{183} (2025), article 104574.
\doi{10.1016/j.spa.2025.104574}.

\bibitem{Smi}
S. Smirnov.
Critical percolation in the plane: conformal invariance, Cardy's formula,
scaling limits. \emph{C. R. Acad. Sci. Paris S\'er. I Math.} \textbf{333}
(2001), 239--244. \doi{10.1016/S0764-4442(01)01991-7}.

\bibitem{Ylaw}
C.-L. Yao.
Law of large numbers for critical first-passage percolation on the triangular lattice.
\emph{Electron. Commun. Probab.} \textbf{19} (2014), no.~18, 1--14.
\doi{10.1214/ECP.v19-3268}.

\bibitem{Ylimit}
C.-L. Yao.
Limit theorems for critical first-passage percolation on the triangular lattice.
\emph{Stochastic Process. Appl.} \textbf{128} (2018), 445--460.
\doi{10.1016/j.spa.2017.05.002}. See \ax{1602.00065v2}.

\bibitem{Ynear}
C.-L. Yao. Asymptotics for 2D critical and near-critical first-passage
percolation. \emph{Probab. Theory Related Fields} \textbf{175} (2019),
975--1019. \doi{10.1007/s00440-019-00908-2}. See \ax{1806.03737}.

\bibitem{Yshape}
C.-L. Yao. Convergence of limit shapes for 2D near-critical first-passage
percolation. \emph{Ann. Inst. Henri Poincar\'e Probab. Stat.}
\textbf{60} (2024), 1295--1333.
\doi{10.1214/22-AIHP1349}. See \ax{2104.01211v3}.

\bibitem{Zhang}
Y. Zhang. Double behavior of critical first-passage percolation.
In \emph{Perplexing Problems in Probability}, Progr. Probab. \textbf{44},
143--158. Birkh\"auser, Boston, 1999.
\href{https://doi.org/10.1007/978-1-4612-2168-5_8}{\texttt{10.1007/978-1-4612-2168-5\_8}}.

\bibitem{Kingman}
J. F. C. Kingman.
The ergodic theory of subadditive stochastic processes.
\emph{J. Roy. Statist. Soc. Ser. B} \textbf{30} (1968), 499--510.
\doi{10.1111/j.2517-6161.1968.tb00749.x}.

\bibitem{KesPerc}
H. Kesten.
\emph{Percolation Theory for Mathematicians}.
Progr. Probab. Statist. \textbf{2}, Birkh\"auser, Boston, 1982.
\doi{10.1007/978-1-4899-2730-9}.
\end{thebibliography}
\end{document}